\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,tabularx,graphicx,longtable,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{deepsea}{RGB}{19,79,115}
\definecolor{lagoon}{RGB}{14,117,108}
\definecolor{ochre}{RGB}{161,76,28}
\definecolor{mist}{RGB}{238,245,248}
\usepackage[colorlinks=true,linkcolor=deepsea,citecolor=lagoon,urlcolor=deepsea,pdfauthor={Eren Ercan}]{hyperref}
\newcommand{\reslink}[1]{\hyperref[#1]{\ref*{#1}}}
\newcommand{\maprow}[3]{\reslink{#1}& #2 & #3\\[2pt]}
\newenvironment{resultmap}{\par\medskip\noindent\begin{minipage}{\linewidth}
\centering\small\textsc{Table of results}\par\smallskip
\begin{tabular}{@{}p{.073\linewidth}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{}}
\toprule\textbf{Link}&\textbf{Hypotheses}&\textbf{Conclusion}\\\midrule}
{\bottomrule\end{tabular}\end{minipage}\par\medskip}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\title[Fermionic transitions and absolute Pl\"ucker coordinates]{Fermionic transition probabilities and the fibres of absolute Pl\"ucker coordinates}
\author[Eren Ercan]{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Fermionic transition probabilities and the fibres of absolute Pl\"ucker coordinates}}
\begin{document}
\begin{abstract}
For every unitary $n\times n$ matrix, its complete occupation-basis
transition matrix in the $\lfloor n/2\rfloor$-particle sector
determines every particle-number transition matrix by explicit
rational linear maps.  We classify the entire fibre modulo input
and output phases, including every zero pattern.  Its size is
$2^c$, where $c$ counts the represented canonical two-sum
components that are not phase equivalent to real orthogonal
matrices.  Every independent component conjugation has a
unitary representative.  The sharp maximum is
$2^{\lfloor(n-1)/2\rfloor}$ and is attained in every size by
connected chains of Fourier components.  Over every field squared minors determine rectangular matrices up to row and column signs.

The classification extends to rectangular matrices over any field
with an involution. At fixed positive matrix rank $t$ the sharp maximum
is $2^{t-1}$ for every nontrivial involution. We determine which
characteristics admit linear reconstruction from the middle
sector, even if the coefficients can depend on the field and involution.
For arbitrary configurations with a nonzero complementary product we
describe the whole fibre by component Gale dualities and unconstrained
upper triangular blocks modulo scalar rescaling. In sizes five and seven, linear recovery works even in characteristic two.
At size four in characteristic two, a nontrivial involution admits
recovery from middle data as a set map only over the four-element field.
For an arbitrary $r$-dimensional subspace of $\mathbb C^m$,
we also classify the complete fibre of its normalized absolute
Pl\"ucker coordinates modulo coordinate phases.
The count is $2^c$, where $c$ counts the non-real represented
three-connected canonical matroid components, and the sharp
maximum is $2^{\max\{0,\min(r,m-r)-1\}}$.
The same classification applies to projection determinantal
point processes, to rescaling classes of complex matroid
representations, and to coordinatewise modulus images of
subspaces.  For a unitary operator, its single middle-particle
sector therefore determines its entire coherent input-output
intensity relation.
Explicit nonnegative Pl\"ucker discriminants of conditional
occupation laws identify every component that contributes a
binary ambiguity, so the fibre size is determined
directly by the data.
For the Baker--Huh--Kummer--Lorscheid absolute-square map on
$\overline M_{0,N}(\mathbb C)$, we also determine every fibre
over its image. Independent conjugation of the labelled
components gives $2^c$ points, with sharp maximum
$2^{\lfloor(N-2)/2\rfloor}$ for every $N\geq3$.
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\begin{resultmap}
\maprow{d2:complete-unitary-fibre}{One middle sector, all inputs and outputs}{Independent component conjugations give every phase class.}
\maprow{d2:configuration-input}{Direct sums of stable configurations}{Complementary products determine the components up to Gale duality.}
\maprow{nonsplit}{Two disjoint labelled bases over any field}{Stable blocks have independent Gale choices. The remaining blocks are parametrized by acyclic directed graphs.}
\maprow{d2:involution-complete-fibre}{Unitary over an involution field}{Determinant normalization realizes every component over the field.}
\maprow{rect}{Rectangular matrices}{The norm-minor result allows arbitrary shapes and zero patterns.}
\maprow{d2:middle-recovery-over-rings}{$\lfloor n/2\rfloor!$ invertible}{Inclusion maps recover every sector.}
\maprow{d2:slater-complete-fibre}{Arbitrary complex subspaces}{Both rank and corank bound the number of choices.}
\maprow{d2:data-only-fibre-count}{Occupation probabilities}{Conditional laws test the contributing components.}
\maprow{d2:stable-curve-complete-fibre}{Stable marked rational curves}{One binary choice per non-real marked component.}
\maprow{rankbound}{Rank $t>0$, nontrivial involution}{The maximum for each rectangular shape is $2^{t-1}$, including singular matrices.}
\maprow{linearboundary}{All unitary sources in a given characteristic}{A sharp prime boundary for universal linear recovery.}
\maprow{failurefour}{Size four in characteristic two}{A pair of unitaries separates middle from full data over every nontrivial involution field except $\mathbb F_4$.}
\end{resultmap}
\section{Complete transition fibres of passive fermionic linear optics}
\label{d2:fermionic-section}

For $U\in\mathrm U(n)$ and $0\leq r\leq n$, define the matrix
\begin{equation}\label{d2:transition-definition}
 T_r(U)_{I,J}=|\det U[I,J]|^2,
 \qquad I,J\in\binom{[n]}r.
\end{equation}
Its columns index occupation-basis inputs and its rows index
occupation-basis outputs.  It is the transition-probability matrix of
the exterior-power representation $\bigwedge^rU$, which describes
passive, or number-conserving, fermionic linear optics
\cite{D2AaronsonGrewal,D2ChristensenZhao}.
All input and output labels remain fixed throughout this section.
Two unitary matrices are \emph{phase equivalent} if
$V=D_1UD_2$ for diagonal unitary matrices $D_1,D_2$.

A represented matroid records the rank of each subset of labelled
columns. Projective equivalence allows a change of frame and nonzero
individual column rescalings. A rank-$r$ configuration on $2r$ labels
is called stable here if each proper nonempty subset $S$ satisfies
$|S|<2r(S)$. A two-separation has at least two labels on either side
and the two ranks add to $r+1$. Splitting adds the line of intersection
to each side as a virtual label. The inverse operation identifies the
two lines and deletes the virtual labels.

Associate to $U$ the labelled configuration
$C(U)=[I_n\mid U]$ of $2n$ points.  Its stable summands have canonical
Cunningham--Edmonds two-sum decompositions.  Every interface point in
these decompositions is retained as a labelled point of its component.
Lemma~\ref{d2:unitary-two-sum} below gives a unitary matrix for each
represented component.  Let $c(U)$ be the number of these components
whose unitary matrix is not phase equivalent to a real orthogonal
matrix.  Rank-one summands contribute zero.

\begin{theorem}\label{d2:complete-unitary-fibre}
Let $n\geq2$ and $k=\lfloor n/2\rfloor$.
For every $U\in\mathrm U(n)$ the following statements hold.
\begin{enumerate}
\item The single matrix $T_k(U)$ determines all the matrices $T_r(U)$
by explicit rational linear maps depending only on $n$ and $r$.
\item There are precisely $2^{c(U)}$ phase-equivalence classes of
unitary matrices $V$ satisfying $T_k(V)=T_k(U)$.
All of them are obtained by independently conjugating the
$c(U)$ non-real represented components and performing their original
labelled unitary two-sums and orthogonal direct sums.
\item Modulo phase equivalence and simultaneous complex conjugation,
the number of classes is $1$ if $c(U)=0$ and $2^{c(U)-1}$ otherwise.
\item If $b(U)$ is the number of connected components of the bipartite
support graph of $U$, then
\begin{equation}\label{d2:unitary-sharp-bound}
 c(U)\leq\left\lfloor\frac{n-b(U)}2\right\rfloor.
\end{equation}
The global maximum of the number of phase classes is
$2^{\lfloor(n-1)/2\rfloor}$, and it is attained for every $n$ by
matrices with connected support.
\end{enumerate}
For $n=1$ there is one phase class and every transition probability is
one.
\end{theorem}

The theorem concerns occupation-basis probabilities without sampling error with one
application of the unknown transformation.  It imposes no genericity
or nonzero-entry assumption.  Its conclusion is an identifiability
statement; query complexity and stability under statistical error
require additional estimates.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\node[anchor=west,text=deepsea] at (-.5,2.25) {$P=[B\ p],\quad Q=[q;D]$};
\foreach \x/\y/\w/\h/\t/\c in {0/0/1.6/1.6/B/lagoon,1.6/0/2.4/1.6/pq/ochre,0/-1/1.6/1/0/deepsea,1.6/-1/2.4/1/D/lagoon}{
 \draw[draw=\c,fill=\c!8] (\x,\y) rectangle ++(\w,\h);
 \node at (\x+\w/2,\y+\h/2) {$\t$};}
\draw[->,thick,deepsea] (4.35,.35)--(5.5,.35);
\foreach \x/\i in {7/0,11/1}{
 \foreach \y/\j in {1.4/0,-.7/1}{
 \node[draw=deepsea,rounded corners,fill=mist,minimum width=3cm] (n\i\j) at (\x,\y)
 {$G(P_{\i},Q_{\j})$};}}
\draw[<->,lagoon] (n00)--(n10) node[midway,above]{$P$};
\draw[<->,lagoon] (n01)--(n11);
\draw[<->,ochre] (n00)--(n01) node[midway,left]{$Q$};
\draw[<->,ochre] (n10)--(n11);
\node at (9,.35) {$P_1=\overline P,\ Q_1=\overline Q$};
\end{tikzpicture}
\caption{The rank-one interface $pq$ joins two unitary components.
With $P_0=P$, $Q_0=Q$, the square shows the four choices when both
components are non-real and three-connected. Global conjugation exchanges
opposite corners. Two copies of the Fourier matrix of size three give
this square in size five.}
\end{figure}

\subsection{One particle-number sector recovers the complete family}

For $A\in\mathrm{GL}_n(\mathbb C)$ put
\begin{equation}\label{d2:complement-observation}
 q_{I,J}(A)=(-1)^{\sum I+\sum J}
 \frac{\det A[I,J]\det A[I^c,J^c]}{\det A},
 \qquad |I|=|J|.
\end{equation}
Jacobi's complementary-minor identity gives
\begin{equation}\label{d2:unitary-jacobi}
 q_{I,J}(U)=|\det U[I,J]|^2.
\end{equation}
For a permutation $\sigma\in S_n$ define
\[
 z_\sigma(A)=\frac{\operatorname{sgn}(\sigma)
                  \prod_i a_{i,\sigma(i)}}{\det A}.
\]
The determinant expansion, grouped by the images of $I$, gives the
identity
\begin{equation}\label{d2:birkhoff-marginal}
 q_{I,J}(A)=\sum_{\sigma(I)=J}z_\sigma(A).
\end{equation}
Thus every size block of the observation matrix is the action of the
same element of $\mathbb C[S_n]$ on subsets of that size.  No positivity
of the coefficients $z_\sigma$ is asserted or needed.

Let $W_r$ have the $r$-subsets of $[n]$ as an orthonormal basis.  For
$r\leq k$ define the inclusion matrix
\[
 E_{r,k}:W_r\longrightarrow W_k,
 \qquad (E_{r,k})_{K,I}=\mathbf1_{I\subseteq K}.
\]
Every permutation intertwines these inclusion maps.  Consequently,
if $Q_r(A)=(q_{I,J}(A))$, then
\begin{equation}\label{d2:inclusion-intertwining}
 Q_k(A)E_{r,k}=E_{r,k}Q_r(A).
\end{equation}
The convention in \eqref{d2:birkhoff-marginal} uses the transposes of
the usual permutation matrices; their inverses satisfy the same
intertwining identity.

\begin{lemma}\label{d2:middle-injection}
For $0\leq r\leq k\leq n/2$, the matrix $E_{r,k}$ has full column
rank over $\mathbb Q$.
\end{lemma}

\begin{proof}
Let $u:W_j\to W_{j+1}$ sum the immediate supersets and let
$d=u^T$ sum the immediate subsets.  A direct count on each basis
subset gives
\[
 (du-ud)|_{W_j}=(n-2j)I.
\]
Hence for a real vector $v\in W_j$,
\[
 \|uv\|^2=\|dv\|^2+(n-2j)\|v\|^2.
\]
The map $u$ is injective for $j<n/2$.  Since
$u^{k-r}=(k-r)!E_{r,k}$, the required inclusion map is injective.
Its entries are integers, so real and rational ranks agree.
\end{proof}

It follows that the explicit formula
\begin{equation}\label{d2:middle-recovery}
 Q_r(A)=(E_{r,k}^TE_{r,k})^{-1}E_{r,k}^T
             Q_k(A)E_{r,k}
 \qquad (r\leq k)
\end{equation}
recovers every lower block.  Complementation of subsets gives
$q_{I,J}=q_{I^c,J^c}$ and recovers the remaining blocks.  This proves
the first assertion of Theorem~\ref{d2:complete-unitary-fibre}.
It also proves the corresponding statement for every invertible
complex matrix, before restriction to its unitary real form.

\subsection{Unitary configurations and unitary two-sums}

\begin{lemma}\label{d2:unitary-polystable}
The configuration $C(U)$ is polystable.  Its stable summands are
precisely the connected components of the bipartite support graph
of $U$.  They are orthogonal direct summands.
\end{lemma}

\begin{proof}
Let $L\subseteq\mathbb C^n$ be a subspace and $P_L$ its orthogonal
projection.  Each of the two orthonormal bases has total projection
trace $\dim L$.  The total number of its labelled vectors lying in
$L$ is therefore at most $2\dim L$.  If equality holds, every other
label has zero projection onto $L$, so it lies in $L^\perp$.
Moreover, precisely $\dim L$ vectors of each basis lie in $L$.
Thus equality yields a common orthogonal splitting of the two
bases, represented by square diagonal blocks of $U$ after separately
ordering its row and column labels.  Repeating gives stable summands.
A further tight subset exists in a block precisely when its support
graph disconnects.  This proves the assertion, including uniqueness
of the labelled summand partition.
\end{proof}

A nontrivial two-separation of a stable balanced rank-$n$ configuration
on $2n$ labels has both sides of deficiency one:
$|S|=2r(S)-1$ and $|S^c|=2r(S^c)-1$.
Indeed, stability makes both deficiencies positive integers, and their
sum is two.  In the chart $[I_n\mid U]$, write
$S=I\sqcup J$, where $I$ consists of identity labels and $J$ of
$U$-column labels.  With $a=|I|$, $b=|J|$ and
\[
 x=\operatorname{rank}U[I^c,J],\qquad
 y=\operatorname{rank}U[I,J^c],
\]
the two deficiency equations give
$b-a=2x-1$ and $a-b=2y-1$.  Thus $x+y=1$.
After orienting the separation so that $x=0$, one has $a=b+1$.
This proves that the original unitary matrix itself has the block
form used next; no ambient change of its Hermitian form is required.

\begin{lemma}\label{d2:unitary-two-sum}
Suppose a balanced two-separation is displayed as
\begin{equation}\label{d2:unitary-gluing}
 U=G(P,Q)=
 \begin{pmatrix}B&pq\\0&D\end{pmatrix},\qquad
 P=[B\ p],\qquad Q=\begin{bmatrix}q\\D\end{bmatrix},
\end{equation}
where $B$ is $r\times(r-1)$, $D$ is $(s-1)\times s$, and
$n=r+s-1$.  The rank-one factorization $pq$ can be scaled so that
$P\in\mathrm U(r)$ and $Q\in\mathrm U(s)$.
Conversely, the displayed gluing of any such unitary matrices is
unitary.  Replacing either component by its complex conjugate
therefore gives a unitary representative of its partial
Gale dual.
\end{lemma}

\begin{proof}
The equations $U^*U=UU^*=I$ yield
\[
 B^*B=I_{r-1},\quad DD^*=I_{s-1},\quad
 B^*p=0,\quad qD^*=0.
\]
For example $B^*pq=0$ implies $B^*p=0$ because $q\ne0$; the other
orthogonality equation is similar.  Since $B$ spans a codimension-one
orthonormal subspace, its orthogonal complement is the line of $p$.
The top-left equation
$BB^*+\|q\|^2pp^*=I_r$ then gives
$\|p\|^2\|q\|^2=1$.
Replace $(p,q)$ by $(p/\|p\|,\|p\|q)$.  Both added vectors now
have norm one.  The columns of $P$ and the rows of $Q$ are
orthonormal, proving both unitary assertions.

Conversely $BB^*+pp^*=I_r$, $DD^*=I_{s-1}$ and $qD^*=0$ imply
$G(P,Q)G(P,Q)^*=I_n$ directly.  The inverse-transpose identity
\begin{equation}\label{d2:gluing-dual-equivariance}
 G(P,Q)^{-T}=G(P^{-T},Q^{-T})
\end{equation}
holds for all invertible $P,Q$.
To see it, write $P^{-1}=[X;w]$ and $Q^{-1}=[v\ Y]$.  Then
\[
 G(P,Q)^{-1}=\begin{pmatrix}X&0\\vw&Y\end{pmatrix}.
\]
For unitary matrices, inverse transpose is complex conjugation.
The formula therefore gives the required representatives with
every original and virtual label preserved.
\end{proof}

Recursively applying Lemma~\ref{d2:unitary-two-sum} to the canonical
two-sum forest produces a unitary matrix for every component.
Different scalings of the interface factors affect only phase
equivalence classes.

\begin{lemma}\label{d2:diagonal-to-phase}
If $U,V\in\mathrm U(n)$ and $V=LUR$ with invertible complex diagonal
matrices $L,R$, then $U$ and $V$ are phase equivalent.
\end{lemma}

\begin{proof}
Put $a_i=|L_{ii}|^2$ and $b_j=|R_{jj}|^2$.
The equation $V^*V=I$ gives
$U^*\operatorname{diag}(a)U=\operatorname{diag}(b^{-1})$.
Multiplication by $U$ gives
\[
 \operatorname{diag}(a)U=U\operatorname{diag}(b^{-1}).
\]
Hence $a_i b_j=1$ whenever $u_{ij}\ne0$.
In the polar decompositions $L=D_1|L|$, $R=|R|D_2$, the positive
factors cancel on every nonzero entry of $U$.  Thus $V=D_1UD_2$.
\end{proof}

\begin{lemma}\label{d2:self-associated-real}
A unitary component is projectively self-associated if and only if
it is phase equivalent to a real orthogonal matrix.
\end{lemma}

\begin{proof}
Self-association means that $P^{-T}=\overline P=LPR$ for invertible
diagonal matrices $L,R$.  Lemma~\ref{d2:diagonal-to-phase} allows
$L,R$ to be chosen unitary.  Choose diagonal unitary matrices
$S,T$ with $S^2=L$ and $T^2=R$.  Since
$L=S/\overline S$ and $R=T/\overline T$, one has
$\overline{SPT}=SPT$.  This is a real unitary matrix and is therefore
orthogonal.  The converse follows by reversing the argument.
\end{proof}

\subsection{The complete exceptional fibre}

For $[I_n\mid A]$ with $A$ invertible, complementary products
mean the coordinates in \eqref{d2:complement-observation}, or equivalently
the maximal minors times their labelled complementary minors, up to a
common factor and fixed ordering signs. Gale duality replaces the row
space by its annihilator for the bilinear pairing. In this chart it
sends $A$ to $A^{-T}$ up to diagonal signs. Call a represented component
self-associated if this preserves its projective class with all labels
fixed. The proof of the next theorem is in Appendix~\ref{app:gale}.

\begin{theorem}[Complementary-product fibre theorem]
\label{d2:configuration-input}
Let $C=[I_n\mid A]$ be a direct sum of stable balanced represented
configurations over a field.  In the space of such labelled
configurations modulo projective equivalence, its complete
complementary-product fibre consists precisely of the independent
Gale duals of the represented components in their canonical two-sum
forests.  The interface labels are retained.  If $c$ components are
not self-associated over the field, the fibre has precisely $2^c$
points.  Its labelled stable summand partition is fixed throughout
the fibre.
\end{theorem}

The proof uses the principal minors of $J(A)=
\left(\begin{smallmatrix}0&A\\A^{-1}&0\end{smallmatrix}\right)$.
Across a two-separation their cut-transpose changes $G(P,Q)$ to
$G(P,Q^{-T})$. For unitary matrices this operation conjugates $Q$.

\begin{proof}[Proof of Theorem~\ref{d2:complete-unitary-fibre},
parts~(2) and~(3)]
The middle-sector reconstruction and \eqref{d2:unitary-jacobi}
identify equality of the measured matrices with equality of every
complementary product.  Lemma~\ref{d2:unitary-polystable} permits
application of Theorem~\ref{d2:configuration-input}.
Lemma~\ref{d2:unitary-two-sum} realizes every component duality by
complex conjugation of a unitary component and glues every
choice to a unitary matrix.  Consequently no algebraic
point of this fibre is lost on restriction to the unitary matrices.
Lemma~\ref{d2:diagonal-to-phase} identifies projective equivalence
on this chart with phase equivalence.
Lemma~\ref{d2:self-associated-real} identifies the counted components
with the definition of $c(U)$.  The fibre therefore has precisely
$2^{c(U)}$ phase classes.  Global complex conjugation flips all
$c(U)$ binary choices at once.  This action is free when $c(U)>0$,
which proves the last count.
\end{proof}

\subsection{Sharp bounds and explicit representatives in every size}

\begin{proof}[Proof of Theorem~\ref{d2:complete-unitary-fibre}, part~(4)]
If $r_v$ are the ranks of the canonical components and there are
$b$ stable summands, the rank formula for two-sums gives
\begin{equation}\label{d2:rank-budget}
 \sum_v(r_v-1)=n-b.
\end{equation}
A rank-one unitary matrix is phase equivalent to $[1]$.
Every $2\times2$ unitary matrix is phase equivalent to a real
orthogonal matrix: make its first nonzero row and column entries
real using phases, and orthogonality forces the remaining entry
real; a matrix with a zero entry is a phased permutation matrix.
Thus every component counted by $c(U)$ has rank at least three.
Equation~\eqref{d2:rank-budget} proves
\eqref{d2:unitary-sharp-bound}.

For sharpness take
\[
 F_3=\frac1{\sqrt3}
 \begin{pmatrix}1&1&1\\1&\omega&\omega^2\\1&\omega^2&\omega\end{pmatrix},
 \qquad \omega=e^{2\pi i/3}.
\]
Every entry and every $2\times2$ minor of $F_3$ is nonzero, so
$[I_3\mid F_3]$ represents $U_{3,6}$ and is three-connected.
The phase-invariant rectangle ratio
$(F_3)_{11}(F_3)_{22}/((F_3)_{12}(F_3)_{21})=\omega$ is non-real.
Hence $F_3$ is not phase equivalent to a real matrix.

Glue $c$ such components in a chain by
\eqref{d2:unitary-gluing}.  The resulting matrix is unitary of size
$2c+1$, has connected support, and has precisely these $c$
three-connected components in its canonical tree.
The inherited labels distinguish their independent conjugations,
giving $2^c$ phase classes.  For size $2c+2$, attach the real
orthogonal matrix
$2^{-1/2}\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)$
by one more two-sum.  It adds one to the rank and adds no conjugation
choice.  The cases $n=1,2$ are immediate.  This proves attainment
in every size.
\end{proof}

\begin{corollary}\label{d2:full-support-fibre}
For an entrywise nonzero unitary matrix $U$ of size $n\geq3$, the
middle-sector data determine $U$ up to diagonal phases and global
complex conjugation.  There are two phase classes precisely when
$U$ is not phase equivalent to a real orthogonal matrix.
\end{corollary}

\begin{proof}
The support is connected.  A nontrivial balanced two-separation
would give the nonempty zero block in
\eqref{d2:unitary-gluing}, so no such separation exists.
There is a single canonical component, and the theorem applies.
\end{proof}

\subsection{An all-field orthogonal consequence}

\begin{theorem}\label{d2:orthogonal-all-fields}
Let $K$ be any field and let $A,B\in\mathrm O_n(K)$.
If
\begin{equation}\label{d2:orthogonal-squares}
 \det A[I,J]^2=\det B[I,J]^2
 \qquad\text{for all }|I|=|J|,
\end{equation}
then $B=S A T$ for diagonal matrices $S,T$ satisfying
$S^2=T^2=I$.  Conversely such matrices have identical squared
minors.  In characteristic two, \eqref{d2:orthogonal-squares}
implies $A=B$.
Over $\mathbb R$, it suffices to impose
\eqref{d2:orthogonal-squares} in the single size
$\lfloor n/2\rfloor$.
\end{theorem}

\begin{proof}
Jacobi's identity and $A^{-1}=A^T$ identify the complementary
products of $A$ with its squared minors over every field.
We first show that $[I_n\mid A]$ is a direct sum of stable balanced
configurations without using positivity.
It is semistable because it is the union of two bases.
For a tight subset $S=I\sqcup J$, put
$i=|I|$, $j=|J|$, $x=\operatorname{rank}A[I^c,J]$ and
$y=\operatorname{rank}A[I,J^c]$.
Tightness gives $j-i=2x$.
Inverse nullity together with $A^{-1}=A^T$ gives
$x=y+j-i$.  Hence $x+y=0$ and $i=j$.
Both cross blocks vanish and the tight subset is a diagonal direct
summand.  Recursively split every tight subset.  This produces the
required stable balanced summands over $K$.

Global Gale duality fixes $[I_n\mid A]$ because $A^{-T}=A$.
The uniqueness of the labelled represented components in
Theorem~\ref{d2:configuration-input} then implies that every one
of them is self-associated: global Gale duality dualizes every
component, while preserving its labels.  The complementary-product
fibre therefore has one projective class.  Applied to $B$, this
gives $B=LAR$ for invertible diagonal matrices over $K$.

Orthogonality gives
$A^T L^2 A=R^{-2}$ and hence $L^2A=AR^{-2}$.
On each connected support component, $L_{ii}^2$ has a common value
$\lambda^2$ and $R_{jj}^2=\lambda^{-2}$; one may take $\lambda$
to be any diagonal entry of $L$ on that component.
Replace $L_{ii}$ by $L_{ii}/\lambda$ and $R_{jj}$ by
$\lambda R_{jj}$.  This leaves $LAR$ unchanged and makes the
squares of all diagonal factors equal to one.
In characteristic two a field has only the root $1$ of $x^2=1$,
so $S=T=I$.  The real middle-sector assertion follows from
\eqref{d2:middle-recovery}.
\end{proof}

\subsection{Relation to existing reconstruction results}

Aaronson--Grewal reconstruct a Slater-determinant state using
one-mode correlations in different measurement bases
\cite{D2AaronsonGrewal}.  Christensen--Zhao give learning algorithms
for passive and active fermionic linear optics using controllable
operations between queries and measurements; their fixed-number
version is stated in Corollary~1.4 of \cite{D2ChristensenZhao}.
The measurements in \eqref{d2:transition-definition} specify a
different inverse problem: all occupation-basis input and output
probabilities for one application, with the measurement basis
fixed.  Theorem~\ref{d2:complete-unitary-fibre} describes its entire
exceptional fibre and its sharp growth in $n$.

The complementary-minor span and its Temperley--Lieb description
are established in the immanant literature \cite{D2RhoadesSkandera}.
For $n=4$ the Boolean incidence matrix with entries
$\mathbf1_{\pi(I)=J}$ has size $70\times24$ and fourteen unit
Smith entries, all others zero. Its middle $36\times24$ submatrix has
thirteen unit entries and one entry equal to two. The accompanying
\texttt{check\_incidence.py} computes both Smith forms over the integers
and prints twice a recovery matrix using SymPy. The commutant of the raising,
lowering and weight operators has dimension fourteen over $\mathbb C$,
since the fourfold tensor power of the standard two-dimensional
$\mathfrak{sl}_2$ module has multiplicities $1,3,2$ in dimensions
$5,3,1$. The index two obstructs integral linear recovery on arbitrary
permutation weights. Theorem~\ref{failurefour} treats nonlinear recovery in this size.

\section{Unitary fibres over fields with an involution}
\label{d2:involution-section}

Let $K$ be a field with an involution $\sigma$; the identity
involution is allowed.  Put $a^*=\sigma(a)$ for scalars,
$M^*=\sigma(M)^T$ for matrices, and $N(a)=a\sigma(a)$.
Write
\[
 \mathrm U_n(K,\sigma)=\{U\in\mathrm{GL}_n(K):U^*U=I\}.
\]
A \emph{phase} is an element $a\in K^\times$ with $N(a)=1$.
Phase equivalence means multiplication on the left and right by
diagonal matrices of phases.  Define the complete norm-minor data
by
\[
 T_r^\sigma(U)_{I,J}=N(\det U[I,J]),
 \qquad |I|=|J|=r.
\]
These are algebraic norm data; their probability interpretation
applies to complex conjugation over $\mathbb C$.

Every canonical represented component of $[I\mid U]$ has a
unitary matrix representative, as proved below.  Let
$c_\sigma(U)$ count the components whose represented configuration
is not projectively equivalent over $K$ to its $\sigma$-conjugate,
with every original and virtual interface label fixed.

\begin{theorem}\label{d2:involution-complete-fibre}
For every field $K$ with an involution, every $n\geq1$ and every
$U\in\mathrm U_n(K,\sigma)$, the complete family
$(T_r^\sigma(U))_{r=0}^n$ has precisely $2^{c_\sigma(U)}$
phase-equivalence classes of unitary preimages over $K$.
They are obtained by independently applying $\sigma$ to the
non-self-associated canonical represented components and
performing their original labelled gluings.
All these operations have unitary representatives over $K$.

If $b$ is the number of connected components of the bipartite
support graph of $U$, then
\[
 c_\sigma(U)\leq\left\lfloor\frac{n-b}{2}\right\rfloor.
\]
This bound is sharp over $\mathbb C$ with complex conjugation.
If $k=\lfloor n/2\rfloor$ and $\operatorname{char}K=0$ or
$\operatorname{char}K>k$, the single block $T_k^\sigma(U)$ has
the same complete fibre.
\end{theorem}

The criterion in this theorem is projective self-association over
$K$.  Its equivalence with phase equivalence to a real orthogonal
matrix was proved over $\mathbb C$ in
Lemma~\ref{d2:self-associated-real}; no such descent criterion is
required for a general involution.

\subsection{Rank identities and determinant normalization}

For a subset of labels $S=e_I\sqcup U_J$, put $i=|I|$, $j=|J|$,
\[
 x=\operatorname{rank}U[I^c,J],\qquad
 y=\operatorname{rank}U[I,J^c].
\]
The inverse-nullity identity, together with $U^{-1}=U^*$, gives
$x-y=j-i$.  Since $r(S)=i+x$, this yields the identity
\begin{equation}\label{d2:involution-deficiency}
 2r(S)-|S|=x+y.
\end{equation}
Thus $[I\mid U]$ is semistable over $K$.
Every tight set has $x=y=0$ and $i=j$, so it gives a
square block decomposition of $U$ after separately ordering its
row and column labels.  Repeating gives stable summands, which
are precisely its support components.  At a balanced
two-separation of a stable summand, $x+y=1$; orienting it so
that $x=0$ gives the original block form
\[
 U=\begin{pmatrix}B&pq\\0&D\end{pmatrix},\qquad
 P=[B\ p],\qquad Q=\begin{bmatrix}q\\D\end{bmatrix}.
\]
Here $P,Q$ are invertible because they are the two completed
represented components.

The identities $U^*U=UU^*=I$ give
\[
 B^*B=I,\quad B^*p=0,\quad DD^*=I,\quad qD^*=0,
 \quad (p^*p)(qq^*)=1.
\]
For example, $B^*p=0$ follows from the off-diagonal block
$B^*pq=0$ because $q\ne0$.
Set $a=p^*p$ and $d=\det P$.
Taking determinants of $P^*P=\operatorname{diag}(I,a)$ gives
\begin{equation}\label{d2:determinant-norm-normalization}
 a=N(d)\ne0.
\end{equation}
Consequently the reciprocal replacements
\[
 p'=p/d,\qquad q'=dq
\]
leave $pq$ unchanged and make both $P'=[B\ p']$ and
$Q'=[q';D]$ unitary.
This gives an explicit normalization using an element of $K$.

Conversely, gluing any two such unitary matrices gives a unitary
matrix: multiplying the displayed block matrix by its adjoint
uses $B^*p=0$, $qD^*=0$, $p^*p=qq^*=1$ and the component
unitary identities.
The whole gluing also satisfies
\[
 G(P,Q)^{-T}=G(P^{-T},Q^{-T}),
\]
so replacing either unitary component by its $\sigma$-conjugate
is precisely its partial Gale dual and stays in the unitary group.
The argument works in characteristic two as well.

\subsection{A diagonal orbit meets the unitary source in one phase orbit}

Suppose that $V=LUR$ is unitary, where $L,R$ are invertible
diagonal matrices over $K$.  Writing
$H_L=\operatorname{diag}(N(L_i))$ and
$H_R=\operatorname{diag}(N(R_j))$, unitarity gives
\[
 U^*H_LU=H_R^{-1},\qquad H_LU=UH_R^{-1}.
\]
Hence $N(L_i)N(R_j)=1$ on every nonzero entry $U_{ij}$.
Within a connected support component the $N(L_i)$ all have a
common value and the $N(R_j)$ have its reciprocal.
Choose one diagonal entry $\lambda=L_{i_0}$ in that
component.  Replacing $L_i$ by $L_i/\lambda$ and $R_j$ by
$\lambda R_j$ leaves $LUR$ unchanged and gives norm one to
every remaining factor.  Thus the two unitary matrices are phase
equivalent over $K$.

Jacobi's complementary-minor identity gives
\[
 q_{I,J}(U)=N(\det U[I,J]),
\]
because $U^{-T}=\sigma(U)$.  Apply Theorem~\ref{d2:configuration-input} to
the stable summands from \eqref{d2:involution-deficiency}.
It gives independent component Gale choices and no other
projective classes.  The determinant normalization realizes all
these choices inside the unitary group over $K$, and the
diagonal-orbit argument identifies precisely its phase classes.
This proves the fibre count in
Theorem~\ref{d2:involution-complete-fibre}.

Every stable balanced rank-two component is a labelled configuration
of four distinct points on a projective line. It is Gale self-associated
over its field of definition. Indeed in the chart with second basis
$A=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ all
entries are nonzero. The ratio $ad/(bc)$ is unchanged under
$A\mapsto A^{-T}$ and determines the orbit under row and column scalings,
by normalizing the first row and column to ones.  Rank-one components also
contribute zero.  Every contributing component therefore has
rank at least three.  The rank budget
$\sum_v(r_v-1)=n-b$ proves the asserted bound.
The complex Fourier chains already constructed attain it.

\subsection{Rectangular matrices and arbitrary involutions}
\begin{theorem}\label{rect}
Let $A\in K^{r\times s}$ over any field with involution $\sigma$.
The norms of all its square minors have $2^c$ preimages modulo
left and right diagonal phases, where $c$ counts the represented
three-connected vertices of $[I_r\mid A]$ not projectively equivalent
to their $\sigma$-conjugates. Each independent choice of conjugations
occurs. Here $c$ counts vertices separately in every connected component,
including the virtual interface labels in the equivalence test. In particular the squared minors over any field determine an
arbitrary rectangular matrix up to row and column signs.
\end{theorem}
\begin{proof}
Use the Hermitian matrix
$H(A)=\left(\begin{smallmatrix}0&A\\A^*&0\end{smallmatrix}\right)$.
Its balanced principal minors are $(-1)^j N(\det A[I,J])$ in size
$2j$, and the others vanish. A phase has scalar norm one. The data determine the entire matroid
by the nonzero maximal minors of $[I_r\mid A]$. Its connected components
are the support components, since the fundamental circuits of the
displayed basis join a nonbasis column to its nonzero rows. Isolated
vertices are fixed. Work in a nontrivial connected block of $H(A)$,
which is irreducible.

For the partition with row set $I$ and column set $J$ on one side,
the cut rank in either direction is
$\operatorname{rank}A[I,J^c]+\operatorname{rank}A[I^c,J]$.
This is the sum of the two matroid ranks less $r$.
In rank one orient the cut to obtain
$A=\left(\begin{smallmatrix}B&pq\\0&D\end{smallmatrix}\right)$,
now without any size constraints on the diagonal blocks. The common
line is spanned by $(p,0)^T$. Thus the first completed representation
has nonbasis block $[B\ p]$ and the second has nonbasis block
$[q;D]$, taking the interface as its first basis label.
In the notation of \eqref{gf:cut-transpose-definition}, take
$\alpha=(p,0)^T$, $\beta=(0,q^T)^T$ in block notation and
$\eta=\sigma(\beta),\ \zeta=\sigma(\alpha)$.
Substitution gives $H(A')$ with
\[
 A'=\begin{pmatrix}B&p\sigma(q)\\0&\sigma(D)\end{pmatrix}.
\]
The operation thus conjugates the second completed side.

Theorem~1.1 of \cite{D2CGGR} applies to these matrices. Changing
factors or transporting a cut past a diagonal similarity changes its
output only by diagonal similarity. Each step may therefore use the
displayed Hermitian representative. Transposition gives global
conjugation. A final diagonal similarity between two Hermitian
representatives has constant diagonal norm on a connected block
by comparing opposite entries. Dividing by one diagonal entry makes
all factors phases.

The canonical decomposition \cite{D2CunninghamEdmonds,D2DensityCritical}
displays each two-separation at an edge or by splitting a circuit or
cocircuit vertex. The latter have unique representations up to scaling,
defined over the prime field. Thus each step only changes vertex
conjugations. Gluing and the rooted-subtree argument of
Appendix~\ref{app:gale} realize all choices and distinguish them
projectively, since interface intersections and leaf rescalings apply
also without stability. If two choices agree projectively then the
matrices differ by row and column scalings. Equality of entry norms
forces their norm factors to be reciprocal across each edge. Dividing
on the row side by one row factor and multiplying on the column side
by it converts the scalings into phases. This proves the count.
For the identity involution all vertices are fixed and the phases
square to one.
\end{proof}

There is a direct way to see the sign conclusion. In characteristic
two the entry squares suffice. Otherwise compare the signs on a
chordless cycle of the bipartite support. Its determinant has two
nonzero terms $u,v$ including their permutation signs. Their squares
are fixed, and the determinant square fixes $2uv$. The product of
the relative signs on the cycle is therefore one. Splitting cycles
along chords proves this for all cycles, so propagation along a
spanning forest factors the signs into row and column signs.

\subsection{The sharp bound at fixed matrix rank}
\begin{theorem}\label{rankbound}
Let $A$ be an $r\times s$ matrix of positive rank $t$.
If $b$ components of the bipartite support graph contain an edge,
its norm-minor fibre modulo phases has at most $2^{t-b}$ classes.
For every nontrivial involution and every
$1\le b\le t\le\min(r,s)$ the bound is attained.
The zero matrix has one class.
\end{theorem}
\begin{proof}
At a two-separation in Theorem~\ref{rect}, write the nonbasis block
as $\left(\begin{smallmatrix}B&pq\\0&D\end{smallmatrix}\right)$.
Put $e=1$ if $p$ lies outside the column space of $B$, and zero
otherwise. Define $f$ similarly for $q$ and the row space of $D$.
Column and row elimination gives
\[
 \operatorname{rank} A=\operatorname{rank} B+\operatorname{rank} D+ef,\qquad
 \operatorname{rank}[B\ p]+\operatorname{rank}[q;D]-\operatorname{rank} A=e+f-ef\le1.
\]
Both completed blocks are nonzero since $p,q\ne0$. Consequently
the sum of the ranks minus one per component cannot increase on
splitting. A rank-one block is a column times a row and can be
scaled to a zero-one matrix. Hence each vertex with two choices
uses at least one unit of this budget. Isolated coordinates have no
choice. This proves the exponent bound even if $A$ is singular.

Take $a\ne\sigma(a)$ and the two-by-two matrix
$\left(\begin{smallmatrix}1&1\\1&a\end{smallmatrix}\right)$.
It is invertible, represents a four-point line in the identity
chart, and its rectangle ratio distinguishes it from its conjugate.
A chain of $l$ such blocks joined by \eqref{d2:unitary-gluing}
without the unitarity condition has size and rank $l+1$.
Indeed the two completed square matrices are invertible and the
inverse in the gluing proof applies. Its $l$ labelled four-point
vertices can be conjugated independently. Use one such chain of
size $t-b+1$, taking a single nonzero entry for size one, and
$b-1$ scalar blocks. Extra rows or columns can be copies of existing
ones. Every minor with a repeated row or column vanishes, and all
others reduce up to sign to old minors. Restricting to the old matrix
distinguishes the classes after padding, while rank and $b$ stay fixed.
\end{proof}

\subsection{Integral middle-sector reconstruction}

The recovery maps admit a smaller uniform localization than
the rational Gram formula in \eqref{d2:middle-recovery} suggests.
We give the integral basis argument underlying the inclusion
diagonal form \cite{D2Wilson}.

For a subset $A=\{a_1<\cdots<a_i\}\subseteq[n]$, call $A$
\emph{ballot} when $a_j\geq2j$ for every $j$.
In the free module on the $r$-subsets, write
\[
 \langle A\rangle_r=\sum_{\substack{R\supseteq A\\|R|=r}}[R].
\]

\begin{lemma}\label{d2:integral-ballot-basis}
The vectors $\langle A\rangle_r$, indexed by ballot subsets
with $|A|\leq\min(r,n-r)$, form a basis over $\mathbb Z$.
For $r\leq k\leq n/2$ one has
\[
 E_{r,k}\langle A\rangle_r
 =\binom{k-|A|}{r-|A|}\langle A\rangle_k.
\]
\end{lemma}

\begin{proof}
We prove the basis assertion by induction on $n$.
First consider $r\leq n/2$ and split the $r$-subsets according
to whether they contain $n$.
The ballot sets not containing $n$ index a basis of the upper
summand on $[n-1]$; those containing $n$ have the form
$A'\cup\{n\}$ with $A'$ ballot of size at most $r-1$, and
their vectors have upper component zero and lower component
$\langle A'\rangle_{r-1}$.
The resulting basis matrix is block triangular with unimodular
diagonal blocks from the induction hypothesis.
At $n=2r$, the upper summand has level $r$ on $n-1$ labels,
so the above-midpoint assertion from the induction hypothesis
is used there.

For $r>n/2$, put $s=n-r$ and complement subsets.
The complement of $\langle A\rangle_r$ is
\[
 \sum_{B\subseteq A}(-1)^{|B|}\langle B\rangle_s.
\]
Every subset of a ballot set is ballot.  This change of basis
is triangular under inclusion, with diagonal entries
$(-1)^{|A|}$, so it is unimodular.  This proves the induction
for all levels, starting with the rank-zero case.
Finally, for a fixed $k$-subset $K$ containing $A$, the number
of intermediate $r$-subsets is
$\binom{k-|A|}{r-|A|}$, proving the displayed map formula.
\end{proof}

\begin{theorem}\label{d2:middle-recovery-over-rings}
Let $k=\lfloor n/2\rfloor$.
Over every commutative ring in which $k!$ is invertible, the
middle complementary-product block of an invertible $n\times n$
matrix determines all its complementary-product blocks by fixed
linear maps defined over $\mathbb Z[1/k!]$.
In particular, the conclusion holds over fields of
characteristic zero or characteristic greater than $k$.
\end{theorem}

\begin{proof}
In the integral ballot bases, define a left inverse $L_{r,k}$
of $E_{r,k}$ by sending $\langle A\rangle_k$ to
\[
 \binom{k-|A|}{r-|A|}^{-1}\langle A\rangle_r
 \quad\text{if }|A|\leq r,
\]
and to zero otherwise.  Each nonzero diagonal factor divides
$k!$, so this map is defined over $\mathbb Z[1/k!]$.
The integral determinant expansion
\eqref{d2:birkhoff-marginal} and the inclusion intertwining
\eqref{d2:inclusion-intertwining} hold over any commutative
ring when $\det A$ is a unit.  Hence
\[
 Q_r(A)=L_{r,k}Q_k(A)E_{r,k}.
\]
Complementation recovers the higher levels.
This proves the theorem and completes the middle-sector
assertion of Theorem~\ref{d2:involution-complete-fibre}.
The chosen left inverse is an integral-basis construction;
it does not require $E_{r,k}^TE_{r,k}$ to stay invertible in
the residue field.
\end{proof}

\subsection{Where linear reconstruction fails}

By a universal linear recovery in characteristic $p$ we mean fixed
linear formulas for the other blocks from the middle block, working
for every field of that characteristic and every involution.
The formulas below have coefficients in the prime field. This is
a question about linear information. Equality of individual fibres
can be stronger.

\begin{theorem}\label{linearboundary}
For $k=\lfloor n/2\rfloor$ universal linear recovery holds in
characteristic zero. In prime characteristic it holds precisely for
\[
 \boxed{\quad p>k\quad\text{or}\quad p=2,\ n\in\{5,7\}.\quad}
\]
The same boundary holds for arbitrary invertible matrices and their
normalized complementary products. In every excluded characteristic
linear recovery fails on each individual field with any fixed involution,
even with coefficients from that field. Allowing affine constants makes no difference.
\end{theorem}
\begin{proof}
For the two exceptional sizes use both the $k$ and $k+1$ blocks,
related by complementation. For $r<k$ the vertical stack of
$E_{r,k}$ and $E_{r,k+1}$ has a left inverse modulo two.
Indeed in the ballot bases the diagonal pair at $i\le r$ is
$\binom{k-i}{r-i},\binom{k+1-i}{r-i}$. For $k=2$ and $r=1$ the
two values at $i=0$ are $2,3$. For $k=3$ the first value is odd
except at $r=2,i=1$, where the second is $3$.
The intertwining identities now recover $Q_r$. The other positive
cases follow from Theorem~\ref{d2:middle-recovery-over-rings}.

For necessity let $V=\mathbb Z^2$. On $V^{\otimes n}$, permuting places
acts on the weight-$r$ summand by permuting $r$-subsets. We use the
following integral observation. An integral matrix in the rational
span of place permutations is an integral combination of them.
Identify $V^*$ with $V$ by the alternating form. The permutation
tensors then correspond up to signs to bracket products pairing the
first $n$ labels with the last $n$. Here
$[ij]=x_i y_j-y_i x_j$. All perfect matching products belong to their
integral span, by replacing an internal pair in each half with a
difference of two cross matchings via the three-term relation.
Order each bracket increasingly and sort by first indices. If the
second indices have an inversion, the nested pair $[il][jk]$,
$i<j<k<l$, straightens to $[ik][jl]-[ij][kl]$.
For adjacent inversions the first term decreases inversions with
fixed first row, and the second increases the ordered first row
lexicographically. This terminates. The resulting two-row increasing
products have distinct monic leading monomials, using lexicographic
order $x_1>\cdots>x_{2n}>y_1>\cdots>y_{2n}$. The first row determines
the sorted complementary second row. Subtraction of leading terms
therefore proves the integral observation.

On $m$ places let $H_m$ be the average of all permutations times
$L_m=\operatorname{lcm}_{0\le j\le m}\binom mj$. The $j$-block is
the all-ones matrix times $L_m/\binom mj$. Thus $H_m$ is integral,
is nonzero modulo every prime on some block, and by the observation
is an integral sum of place permutations with signs and multiplicities.
To kill the middle block modulo $p$ it suffices that its binomial
coefficient have smaller $p$-valuation than the maximum.
\begin{itemize}
\item In even size use $m=2p$. For odd $p$ the central binomial has
valuation zero whereas $\binom m1$ has valuation one. For $p=2$
the valuations are one and two respectively.
\item In odd size for $p\ge3$ use $m=2p+1$. The two middle
coefficients are units modulo $p$, whereas $\binom m2$ is divisible
by $p$.
\item In odd size for $p=2$ use $m=9$. The middle coefficients
are $126$ and $\binom92=36$ has larger valuation.
\end{itemize}
For any larger size of the same parity tensor this operator with
$I-(12)$ on each additional pair of places. Each extra factor is
nonzero and supported only at weight one. This constructs a combination
of permutations invisible in the middle yet visible in another block.

In fact the obstruction works over each field separately. Every
permutation matrix is unitary for every involution. Its sector arrays
are the corresponding subset permutation matrices, up to the same
transpose convention throughout. A linear recovery formula would
also recover all blocks of every linear combination of these arrays,
contradicting the combination above. This works even if the
coefficients lie in an extension field. An affine constant can be
written using the sum of a middle row by
\eqref{d2:birkhoff-marginal}.

There is also an obstruction on a generic unitary source alone.
Take the rational function field in independent entries of $A$ over
$\mathbb F_p$, with involution $A\mapsto A^{-T}$. This birational
involution makes the generic matrix unitary. Its normalized signed
permutation monomials are linearly independent over the prime field
by clearing the common determinant. Their coefficients in the various
entries of $Q$ are the permutation incidence rows. Thus any prime-field
linear recovery contradicts the invisible combination just constructed.
To exclude coefficients in the whole field, evaluate also on every
generic matrix obtained over a fresh disjoint block of variables:
take countably many independent matrices in one rational function field
and let the involution act on each block separately. A finite list of
coefficients uses only finitely many blocks, and the same independence
argument works over those blocks by evaluating on a fresh one.
A constant is the sum of a middle row. This proves the theorem.
\end{proof}

\begin{corollary}\label{char2orth}
In characteristic two with the identity involution the middle block
determines an orthogonal matrix uniquely in every size, including
sizes excluded from Theorem~\ref{linearboundary}.
\end{corollary}
\begin{proof}
Squaring is injective, so the middle compound itself is known.
For $1\le k<n$ its kernel as a representation of $\mathrm{GL}_n$
is scalar: a kernel element fixes every $k$-plane, hence each line
as an intersection of such planes. A scalar orthogonal matrix in
characteristic two is the identity. Size one is immediate.
\end{proof}

\subsection{A nonlinear boundary in size four}
\begin{theorem}\label{failurefour}
Let $K$ have characteristic two and a nonidentity involution.
For unitary matrices of size four, equality of second-sector norm
data implies equality of all norm-minors if and only if
$K=\mathbb F_4$.
\end{theorem}
\begin{proof}
Let $F$ be the fixed field. If $K\ne\mathbb F_4$, choose a norm-one
element $v$ with $v^3\ne1$. Indeed $x\mapsto x/\bar x$ is injective
on $F$-lines in $K$ and $[K:F]=2$, so there are more than three
choices. Set
\[
 u=v^2,\quad w=u+u^{-1},\quad
 s=(1+v+v^{-1})^{-1},\quad t=1/s,\quad b=s(1+u),
 \qquad \kappa=s^2=1/(1+w).
\]
Here $w\ne0,1$ and $s,t\in F$. Put
\[
 B=\begin{pmatrix} b&b+s\\ b+t&b+s+t\end{pmatrix},\quad
 J=\begin{pmatrix}1&1\\1&1\end{pmatrix},\quad
 S=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 A=\begin{pmatrix}S&J\\ sJ&B\end{pmatrix},\qquad
 A'=\begin{pmatrix}B&sJ\\ J&S\end{pmatrix}.
\]
The first row of $B$ has squared norms $1+\kappa,\kappa$,
since $N(1+u)=w$. Adding $(t,t)$ yields an orthogonal second row of
norm one because $st=1$. Thus $B$ is unitary, with diagonal norms
$1+\kappa$ and off-diagonal norms $\kappa$. The row sums are $s$,
the column sums $t$. Now $J^2=0$, $SJ=J$ and $JB^*=sJ$ show
that $A$ is unitary. Simultaneously exchanging the two blocks of rows
and columns gives $A'$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.68cm,y=.55cm,font=\small]
\foreach \row/\name in {0/12,1/13,2/14,3/23,4/24,5/34}{
 \node at (-.75,-\row){$\name$};\node at (\row,.85){$\name$};
 \foreach \col in {0,...,5}{
 \pgfmathtruncatemacro{\edge}{(\row==0)||(\row==5)}
 \pgfmathtruncatemacro{\anti}{(\row+\col==5)}
 \ifnum\edge=1
  \ifnum\anti=1\node at (\col,-\row){$0$};
  \else\node at (\col,-\row){$1$};\fi
 \else
  \ifnum\anti=1\node[fill=ochre!12,text=ochre] at (\col,-\row){$d$};
  \else\node[text=lagoon] at (\col,-\row){$\kappa$};\fi
 \fi}}
\node[anchor=west,align=left] at (6.4,-2.5)
{$d=1+\kappa\ne0$\\[6pt]
$T_2^\sigma(A)=T_2^\sigma(A')$\\[6pt]
$T_1^\sigma(A)_{11}=0$\\[4pt]
$T_1^\sigma(A')_{11}=d$};
\end{tikzpicture}
\caption{The six pairs index both axes. Block exchange preserves the
displayed matrix and changes every entry norm.}
\end{figure}

For row pairs in one block the second-sector entries are one except
for zero on the opposite pure pair, using $st=1$. For mixed rows
$(i,j)$ the two pure column pairs give $\kappa$. On mixed columns
$(a,c)$ the minor is $S_{ia}B_{jc}+s$.
Its norm is $\kappa$ unless $a\ne i$ and $c\ne j$, when it is
$1+\kappa$. These rules are invariant under the simultaneous exchange.
But the upper-left entries of $A,A'$ have distinct norms.

Over $\mathbb F_4$ the nonzero norm is one. Equality of the middle
blocks gives equality of every pair sum along each row of the entry
norms, by \eqref{d2:inclusion-intertwining}, and along columns by
its adjoint version. Hence the two zero-one support matrices are
equal or complementary. In the latter case all row weights are
one or three. Two singleton
rows of the first matrix occupy distinct columns. Their complementary
rows have a nonzero two-minor using one of those columns and a third
column, whereas the singleton rows do not. Thus each matrix could
have at most one singleton row. Yet across the two matrices there
are four, one at each row position. This contradiction proves
equality of the first sectors. Complementation gives all other sizes.
\end{proof}

\section{Complete fibres of the absolute Pl\"ucker coordinates}
\label{d2:slater-section}

Let $W\subseteq\mathbb C^m$ be an $r$-dimensional subspace.
Choose an $m\times r$ matrix $C$ with orthonormal columns spanning
$W$, and put
\begin{equation}\label{d2:slater-probabilities}
 p_B(W)=|\det C[B,[r]]|^2,
 \qquad B\in\binom{[m]}r.
\end{equation}
These quantities are independent of the orthonormal frame and sum
to one.  They are the normalized squared absolute Pl\"ucker
coordinates, the occupation probabilities of a Slater determinant,
and the probabilities of its projection determinantal point process.
The associated orthogonal projection is $P_W=CC^*$.
Two subspaces are \emph{phase equivalent} if $W'=DW$ for a diagonal
unitary matrix $D$.

The represented matroid of $W$ has ground set $[m]$ and rank function
$r_W(S)=\operatorname{rank} C[S,[r]]$.  Decompose it into connected
components and then into its canonical Cunningham--Edmonds trees.
The latter have vertices that are three-connected matroids,
circuits, or cocircuits, with every virtual interface label retained.
The represented components, not only their abstract matroids,
are part of the data.  Call such a component \emph{real} if it is
projectively equivalent over $\mathbb C$ to a representation with
real entries.  Let $c(W)$ count the non-real three-connected
represented vertices.  Loops, coloops, circuits and cocircuits
contribute zero.

\begin{theorem}\label{d2:slater-complete-fibre}
For every $W\in\operatorname{Gr}(r,m)(\mathbb C)$, precisely
$2^{c(W)}$ phase-equivalence classes of subspaces $W'$ satisfy
\[
 p_B(W')=p_B(W)\qquad\text{for every }B\in\binom{[m]}r.
\]
All these classes arise by independent complex conjugation of the
non-real represented canonical components, followed by their
original labelled two-sum gluings and coordinate direct sums.
Every choice has a subspace representative and an
orthogonal projection with the prescribed probabilities.

For $0<r<m$ the sharp maximum of the number of phase classes is
\begin{equation}\label{d2:slater-sharp-maximum}
 2^{\max\{0,\min(r,m-r)-1\}}.
\end{equation}
For $r=0$ or $r=m$ there is one class.  The bound is attained by
connected represented matroids for every $0<r<m$.
Modulo phases and global complex conjugation, the count is one
when $c(W)=0$ and $2^{c(W)-1}$ otherwise.
\end{theorem}

The conjugation in this theorem is ordinary complex conjugation of
a represented component.  Its relation with Gale duality in the
unitary configuration of Section~\ref{d2:fermionic-section} follows
from the identity $U^{-T}=\overline U$ on that specific source.

\subsection{Projection minors and the positive part of the torus}

The complete projection-minor data follow from
\eqref{d2:slater-probabilities}:
\begin{equation}\label{d2:projection-marginals}
 \det P_W[S]=\sum_{\substack{B\supseteq S\\|B|=r}}p_B(W).
\end{equation}
To prove this identity, use Sylvester's determinant identity and
Cauchy--Binet to write
\[
 \det(I_m+\operatorname{diag}(x)P_W)
 =\det\bigl(C^*\operatorname{diag}(1+x)C\bigr)
 =\sum_{|B|=r}p_B(W)\prod_{i\in B}(1+x_i).
\]
The coefficient of $\prod_{i\in S}x_i$ gives the claim.

\begin{lemma}\label{d2:moduli-diagonal-phase}
Suppose that $W'=DW$ for an invertible complex diagonal matrix
$D$ and that all normalized squared absolute Pl\"ucker coordinates
of $W$ and $W'$ agree.  Then $W$ and $W'$ are phase equivalent.
More precisely, the absolute values of the entries of $D$ are
constant on each connected component of the represented matroid,
and its positive diagonal part stabilizes $W$.
\end{lemma}

\begin{proof}
Set $a_i=|D_{ii}|^2$.  Equality of the normalized probabilities
implies that $\prod_{i\in B}a_i$ has the same value for every basis
$B$ of the matroid.  If $i,j$ lie in a common circuit, extend the
independent set consisting of that circuit with $j$ removed to a
basis $B$.  Its fundamental circuit for $j$ is the given circuit,
so $B-i+j$ is also a basis.  Comparing products gives $a_i=a_j$.
The equivalence relation generated by common circuits is the
connected-component partition, with loops and coloops treated as
singletons.  Thus the $a_i$ are constant on each component.
The represented matroid direct sum is a coordinate direct sum of
$W$, so scalar multiplication on each component preserves $W$.
Removing this positive diagonal factor from $D$ leaves a diagonal
unitary matrix with the same action on the subspace.
\end{proof}

\begin{corollary}\label{d2:component-realness}
A represented component is projectively equivalent to its complex
conjugate if and only if its subspace is phase equivalent to a real
subspace.  Consequently the definition of $c(W)$ is independent
of all frame, interface-scaling, and metric choices.
\end{corollary}

\begin{proof}
Projective equivalence of the column configuration is equivalent
to diagonal equivalence of its row subspace.  A subspace and its
conjugate have the same normalized absolute Pl\"ucker coordinates,
so Lemma~\ref{d2:moduli-diagonal-phase} makes the diagonal matrix
unitary.  If $\overline W=DW$, choose a diagonal unitary square root
$S$ of $D$.  Then $\overline{SW}=SW$, and $SW$ has a real basis.
The converse follows by conjugating a real representative.
Positive rescalings of interface coordinates and changes of frame
preserve this projective property.
\end{proof}

\subsection{A cut-transpose stays inside the projection source}

For a coordinate partition $I\mid I^c$, the projection cut rank is
the connectivity function of the represented matroid:
\begin{equation}\label{d2:projection-cut-rank}
 \operatorname{rank}P_W[I,I^c]
 =r_W(I)+r_W(I^c)-r.
\end{equation}
This identity is due to \cite{D2Villacis}.  In particular,
irreducibility is connectedness and rank-one cuts are precisely
two-separations.

Indeed $E=W\cap\mathbb C^I$ and $F=W\cap\mathbb C^{I^c}$ have
dimensions $r-r_W(I^c)$ and $r-r_W(I)$. For an orthonormal basis
of their orthogonal complement in $W$, both coordinate restrictions
have full column rank. Their product with the second adjointed is the
off-diagonal projection block. Its rank is the number of those basis
vectors, giving \eqref{d2:projection-cut-rank}.
For a cut of rank one, the decomposition of \cite{D2Villacis} follows
by splitting the one remaining unit vector into its two coordinate parts,
\begin{equation}\label{d2:general-projection-cut}
 W=E\oplus F\oplus
       \mathbb C(\sqrt\alpha\,u+\sqrt\beta\,v),
 \quad \alpha,\beta>0,\quad\alpha+\beta=1,
\end{equation}
where $E\subseteq\mathbb C^I$, $F\subseteq\mathbb C^{I^c}$,
and $u,v$ are unit vectors orthogonal to $E,F$ in their respective
coordinate spaces.  Writing $s=\sqrt{\alpha\beta}$, its projection
and a cut-transpose are
\begin{equation}\label{d2:hermitian-cut-transpose}
 P_W=\begin{pmatrix}P_E+\alpha uu^*&suv^*\\
                         svu^*&P_F+\beta vv^*\end{pmatrix},
 \qquad
 P'=\begin{pmatrix}P_E+\alpha uu^*&suv^T\\
                 s\overline v u^*&\overline{P_F}+\beta\overline vv^T
       \end{pmatrix}.
\end{equation}
The second matrix is the orthogonal projection onto
\begin{equation}\label{d2:subspace-cut}
 W'=E\oplus\overline F\oplus
       \mathbb C(\sqrt\alpha\,u+\sqrt\beta\,\overline v).
\end{equation}
Indeed, the summands are orthogonal and the mixed vector has norm
one.  Choosing rank-one cut factors
$\sqrt s\,u$, $\sqrt s\,\overline v$ and their conjugates in the
definition of cut-transposition gives precisely
\eqref{d2:hermitian-cut-transpose}.  Hence it preserves every
principal minor while remaining an orthogonal projection.

In a frame consisting of bases of $E$, $F$ and the mixed vector,
the represented point configuration has one common interface line.
Equation~\eqref{d2:subspace-cut} conjugates the completed
$I^c$-component and leaves the $I$-component unchanged.  Thus it
is ordinary partial conjugation of the represented two-sum.

\subsection{Canonical components give the entire fibre}

We recall the relevant part of the canonical decomposition theorem
\cite{D2CunninghamEdmonds,D2DensityCritical}.
For a connected matroid, every two-separation is either displayed
by an edge of its canonical tree or is obtained by partitioning
the branches and original labels incident to a circuit or cocircuit
vertex.  Every circuit and cocircuit has a real representation
unique up to projective equivalence.  Thus conjugation across any
two-separation changes only the conjugation choices of represented
three-connected vertices.  This includes the extra separations at
circuit and cocircuit vertices, which need not be tree edges.

The represented components and all their virtual interface points
are recoverable from the original labelled representation: at an
edge, intersect the spans of its two sides to obtain the interface
line, and complete the two restrictions by that line.  Repeating
recovers every represented vertex.  Conversely these represented
vertices and their labelled tree determine the projective class
of the glued representation.  To see uniqueness, glue their vector
spaces along the interface lines.  Starting at leaves, a rescaling
of an entire component absorbs each nonzero edge scalar.  A tree
has no remaining cycle compatibility condition.  This argument
does not require equal ranks, equal weights, or stability of a
projective configuration.

\begin{proof}[Proof of the fibre statement in
Theorem~\ref{d2:slater-complete-fibre}]
First assume that the represented matroid is connected.  Then
$P_W$ is irreducible by \eqref{d2:projection-cut-rank}.
The principal-minor classification
\cite[Theorem~1.1]{D2CGGR}, together with
\eqref{d2:projection-marginals}, expresses every projection with
the prescribed probabilities as a sequence of cut-transposes,
followed by diagonal similarity and possibly transposition.
At every step choose the Hermitian factors in
\eqref{d2:hermitian-cut-transpose}.  This keeps the entire sequence
inside the orthogonal projections.  The permitted change of
rank-one factors changes a cut-transpose only by diagonal
similarity, so this choice does not restrict the final equivalence
class.

For Hermitian matrices, diagonal similarity of two matrices having
the same principal minors reduces to unitary diagonal similarity.
In fact, their corresponding off-diagonal absolute values agree
by their $1\times1$ and $2\times2$ principal minors.  If
$Q=D P D^{-1}$, this forces $|D_i|=|D_j|$ on every nonzero
entry of $P$.  Connectedness propagates a common absolute value
through its support, and the scalar cancels in the similarity.
Thus the remaining equivalence is precisely phase equivalence of
the image subspaces.

Every cut-transpose acts by component conjugation as just proved.
The canonical decomposition description shows that arbitrary cuts
produce no additional component operations.  Conversely edge-side
conjugations and global conjugation generate independent
conjugation at each vertex: root the tree, and express the
conjugation at a vertex as its subtree conjugation followed by
those of all its children.  These operations have
projection representatives by \eqref{d2:subspace-cut}.

The labelled component reconstruction shows that choices give
different projective classes precisely when they differ at a
component that is not projectively equivalent to its conjugate.
When the component choices agree up to projective equivalence,
the global subspaces are diagonally equivalent.  Since they have
the same probabilities, Lemma~\ref{d2:moduli-diagonal-phase}
then gives phase equivalence.  By
Corollary~\ref{d2:component-realness}, precisely $c(W)$ vertices
contribute two choices.  This proves the count $2^{c(W)}$.

For a disconnected matroid, its projection is a coordinate direct
sum.  Equality of $1\times1$ and $2\times2$ principal minors fixes
the zero pattern of the projection and hence its labelled
irreducible-block partition.  Apply the connected argument in
each block.  Loops and coloops give fixed zero and unit blocks.
The independent counts multiply.  Finally, global conjugation
flips all $c(W)$ choices simultaneously, giving the stated quotient
count.
\end{proof}

\subsection{The sharp bound for every rank and corank}

\begin{proof}[Proof of \eqref{d2:slater-sharp-maximum}]
For a connected component of rank $r_i$ and corank $s_i$, let
$r_v,s_v$ be the ranks and coranks of its canonical vertices.
The two-sum formulas give both budgets
\begin{equation}\label{d2:rank-corank-budget}
 \sum_v(r_v-1)=r_i-1,
 \qquad
 \sum_v(s_v-1)=s_i-1.
\end{equation}
A non-real represented vertex must have both rank and corank at
least two, since rank-one configurations and their duals are
projectively real.  Thus its contribution to both budgets is at
least one, and $c_i\leq\min(r_i-1,s_i-1)$.
Summing over nontrivial connected components gives
$c(W)\leq\min(r,m-r)-1$ whenever $c(W)>0$; when $c(W)=0$ the
claimed bound is automatic.

For attainment use the rank-two four-point component represented by
\begin{equation}\label{d2:nonreal-four-point-component}
 C_0^T=\begin{pmatrix}1&0&1&1\\0&1&1&i\end{pmatrix}.
\end{equation}
Every $2\times2$ minor is nonzero, so its matroid is $U_{2,4}$.
The projectively invariant ratio is
\[
 \frac{\Delta_{13}\Delta_{24}}{\Delta_{14}\Delta_{23}}=-i.
\]
It is non-real, so the component is not projectively equivalent
to its conjugate.
Here $\Delta_{ab}$ denotes the ordinary, unsquared Pl\"ucker coordinate
of the displayed frame.

Let $q=\min(r,m-r)\geq2$.  A chain of $q-1$ such components has
rank $q$, corank $q$ and $2q$ labels.  Its canonical vertices are
the chosen three-connected $U_{2,4}$ components, giving precisely
$q-1$ binary choices.  Attaching a real $U_{2,3}$ circuit by a
two-sum increases rank by one and leaves corank unchanged.
Attaching a real $U_{1,3}$ cocircuit increases corank by one and
leaves rank unchanged.  These attachments reach every prescribed
$(r,m-r)$ without changing the number of non-real vertices.
All resulting matroids are connected, and their complex
representations produce orthogonal projections.
For $q=1$, a full-support line or hyperplane gives the unique
phase class and attains the bound one.
\end{proof}

\subsection{Fibres on rescaling spaces}

For a fixed complex-representable matroid $M$, let
$\mathcal R_M(\mathbb C)$ denote its labelled complex
representations modulo invertible row operations and nonzero
individual column scalings.  Let $\mathcal A_M$ be the space of
positive coefficient vectors on the bases of $M$, modulo the
rescalings
\[
 (a_B)_B\longmapsto
 \bigl(t\prod_{i\in B}t_i\,a_B\bigr)_B,
 \qquad t,t_i>0.
\]
The squared absolute Pl\"ucker map induces
$\mathcal R_M(\mathbb C)\to\mathcal A_M$.
Its image lies in the rescaling space of representations over the
triangular hyperfield $T_2$ and in the Lorentzian locus
\cite[Section~5.1]{D2BHKL}.

\begin{corollary}\label{d2:rescaling-fibres}
Every fibre in this image has precisely $2^c$ points, where $c$
counts the non-real represented three-connected canonical
components of any representative.  These points are obtained by
independent conjugations of those components.
In particular, the map is injective over a coefficient class
if and only if that class has a real representation.
Modulo global conjugation its fibre is a singleton if and only
if $c\leq1$.
\end{corollary}

\begin{proof}
A positive rescaling of the target coefficients lifts to column
rescaling by positive square roots.  After making that change and
normalizing, every point of the fibre has the same probabilities
as in Theorem~\ref{d2:slater-complete-fibre}.
Lemma~\ref{d2:moduli-diagonal-phase} identifies projective
equivalence of two such representatives with phase equivalence.
The theorem therefore gives the same count.
If all canonical components are real, their real two-sum
representations glue over $\mathbb R$, so the entire representation
is projectively real.  Conversely, the canonical components of a
real representation are real by their interface reconstruction.
This proves the injectivity criterion; the last assertion follows
by simultaneously reversing all conjugation choices.
\end{proof}

For rank two, this is the fibre theorem of
\cite[Lemma~5.17]{D2BHKL}.  The arbitrary-rank statement follows
from the canonical-component analysis above.

\subsection{Coordinatewise modulus images and coherent intensities}

Write
\[
 |W|=\{(|w_1|,\ldots,|w_m|):w\in W\}.
\]
Villacis proves that equality of the principal minors of orthogonal
projections implies equality of these sets
\cite[Theorem~1.1]{D2Villacis}.  Here one can also see this implication on
\eqref{d2:general-projection-cut}. For a vector whose mixed coefficient
is $z\ne0$, leave the first part unchanged and multiply the conjugate
of the second part by $z/\overline z$. This gives a vector in
\eqref{d2:subspace-cut} of the same moduli. At $z=0$ simply conjugate
the second part. The construction reverses, and phases and direct sums
preserve the assertion. The converse follows by coordinate recovery.

\begin{lemma}\label{d2:modulus-cone-converse}
If $W,W'\in\operatorname{Gr}(r,m)(\mathbb C)$ satisfy $|W|=|W'|$,
then all their normalized absolute Pl\"ucker coordinates agree.
\end{lemma}

\begin{proof}
A set $B$ of $r$ labels is a basis precisely when
$|\pi_B(W)|=\mathbb R_{\geq0}^{B}$.  One direction is immediate.
For the other, the coordinate axes belong to $\pi_B(W)$ because
their absolute-value patterns belong to it; these axes span
$\mathbb C^B$.  Thus $|W|$ determines every basis.

Fix a basis $B$ and $i\in B$.  The subspace of $W$ whose
coordinates on $B\setminus\{i\}$ vanish is a line, and its unique
vector with $i$th coordinate one has coordinate magnitudes
determined by $|W|$.  For any fixed frame, write $\Delta_B$ for
its ordinary Pl\"ucker coordinates.  The $j$th magnitude is
$|\Delta_{B-i+j}/\Delta_B|$ for $j\notin B$, by Cramer's rule.
The basis-exchange graph is connected.  These edge ratios therefore
recover the absolute values of all nonzero Pl\"ucker coordinates
up to a common factor.  The normalization
$\sum_B|\Delta_B|^2=1$ fixes that factor.
\end{proof}

\begin{corollary}\label{d2:modulus-cone-fibre}
The following data have precisely the same fibres modulo coordinate
phases: the normalized absolute Pl\"ucker coordinates of a complex
subspace, the complete principal minors of its orthogonal
projection, its projection determinantal point-process law, and
its coordinatewise modulus image $|W|$.
Their complete fibre count and sharp bounds are those of
Theorem~\ref{d2:slater-complete-fibre}.
\end{corollary}

\begin{proof}
Use \eqref{d2:projection-marginals}, the maximal principal minors,
Villacis's theorem, and Lemma~\ref{d2:modulus-cone-converse}.
\end{proof}

For a unitary matrix $U$, let
\[
 \mathcal I_U=\{((|x_i|^2)_{i=1}^n,
                (|(Ux)_j|^2)_{j=1}^n):x\in\mathbb C^n\}.
\]
This is the complete relation between attainable input and output
intensities when the input phases may vary.  The projection onto
the graph of $U$ is
\begin{equation}\label{d2:unitary-graph-projection}
 K_U=\frac12\begin{pmatrix}I&U^*\\U&I\end{pmatrix}.
\end{equation}
Its maximal principal minors are $2^{-n}$ times the labelled
transition probabilities in all particle-number sectors.  This
follows by choosing the orthonormal frame
$2^{-1/2}[I;U]$ and expanding its maximal minors along identity rows.
Consequently the single middle-sector transition matrix determines
$\mathcal I_U$, and conversely $\mathcal I_U$ determines every
transition probability.  The entire ambiguity of this coherent
intensity relation is therefore also classified by
Theorem~\ref{d2:complete-unitary-fibre}.

\subsection{Source scope and comparison with the literature}

The projection cut decomposition and the implication from
projection minors to modulus images are the results of
\cite{D2Villacis}; that paper also identifies projection cut ranks
with matroid connectivity.  The rank-two fibre and the Lorentz
description of its Hermitian determinantal representations are
proved in \cite[Lemmas~5.12--5.17]{D2BHKL}.
The arbitrary-rank classification here uses
the complete principal-minor equivalence theorem
\cite{D2CGGR}, keeps the represented canonical components and
their labels, and combines both rank and corank budgets to obtain
the sharp bound \eqref{d2:slater-sharp-maximum}.

For rank two the determinant pairing can be seen directly. If $C,D$
are two frames with rows $C_i,D_i$ and $z_i=C_i\otimes D_i$, then
\[
 \det(C_i,C_j)\det(D_i,D_j)
 =z_i^T\begin{pmatrix}0&0&0&1\\0&0&-1&0\\0&-1&0&0\\1&0&0&0\end{pmatrix}z_j .
\]
The vectors $z_i$ lie on the Segre quadric. For $D=\overline C$
they represent positive rank-one matrices when nonzero, and the
determinant is the Lorentz form.
\section{Detecting every component ambiguity from the probabilities}
\label{d2:probability-realness-section}

The component count in Theorem~\ref{d2:slater-complete-fibre}
can be read from the original probabilities, without choosing
a complex matrix in their fibre.
For an $(r-2)$-subset $S$ and distinct labels $a,b,c,d$ outside
$S$, put
\[
 A=p_{Sab}p_{Scd},\qquad
 B=p_{Sac}p_{Sbd},\qquad
 C=p_{Sad}p_{Sbc},
\]
where a subscript denotes the union of its labels.  Define
\begin{equation}\label{d2:plucker-triangle-discriminant}
 H_{S;abcd}=2(AB+AC+BC)-A^2-B^2-C^2.
\end{equation}
These are explicit degree-four polynomials in the occupation
probabilities.  For $r<2$ there are no such polynomials.

\begin{theorem}\label{d2:probability-realness}
For every complex subspace $W$, all the quantities
$H_{S;abcd}$ are nonnegative.  The subspace is phase equivalent
to a real subspace if and only if every one of them is zero.
\end{theorem}

\begin{proof}
Use ordinary Pl\"ucker coordinates $\Delta$ of an orthonormal
frame and concatenate $S,a,b$ in that order when a sign matters.
The three-term relation reads
\[
 u-v+w=0,\quad
 u=\Delta_{Sab}\Delta_{Scd},\quad
 v=\Delta_{Sac}\Delta_{Sbd},\quad
 w=\Delta_{Sad}\Delta_{Sbc}.
\]
Then $A=|u|^2$, $B=|v|^2$, $C=|w|^2$ and
\begin{equation}\label{d2:triangle-imaginary-square}
 H_{S;abcd}=4\bigl(\operatorname{Im}(u\overline w)\bigr)^2.
\end{equation}
This proves nonnegativity and the necessity for realness, since
coordinate phases multiply all three terms by the same scalar
of absolute value one.

For sufficiency, choose a basis of the represented matroid and
write a row representation as $[I_r\mid Z]$.
Form the bipartite graph whose vertices are the row labels and
the remaining column labels, with an edge for every nonzero
entry of $Z$.  Row and column rescalings make every edge in a
chosen spanning forest equal to one.  These operations are
projective changes of the labelled representation.
It suffices to prove that the product of alternating entries
around every cycle has a real ratio: the fundamental cycle of
each edge outside the forest then makes that entry real.

Every cycle is a product of chordless cycles, so consider one
of length $2\ell$.  Order its rows and columns so that its
submatrix has nonzero entries $a_i$ in positions $(i,i)$ and
$b_i$ in positions $(i+1,i)$, with indices interpreted cyclically,
and all other entries zero.  Its alternating ratio is
\[
 \frac{\prod_{i=1}^{\ell}a_i}
      {\prod_{i=1}^{\ell}b_i}.
\]
Contract the basis columns outside these rows and then contract
the first $\ell-2$ of the displayed nonbasis columns.
The latter have an invertible lower triangular pivot block.
On the remaining two rows and four labels, the representation
is $[I_2\mid Z']$, where all four entries of $Z'$ are nonzero
and
\[
 \frac{Z'_{11}Z'_{22}}{Z'_{12}Z'_{21}}
 =(-1)^{\ell-2}
   \frac{\prod_i a_i}{\prod_i b_i}.
\]
Indeed, the Schur complement preserves the last two diagonal
entries and the last subdiagonal entry; its other off-diagonal
entry is the product along the contracted path, divided by
the pivot diagonal product, with sign $(-1)^{\ell-2}$.

The six maximal minors of this rank-two contraction are
Pl\"ucker coordinates of the original representation with a
common contracted set of size $r-2$, up to one common nonzero
factor.  Their three-term discriminant is therefore zero by
hypothesis.  Applied to $[I_2\mid Z']$,
\eqref{d2:triangle-imaginary-square} says precisely that
$Z'_{11}Z'_{22}/(Z'_{12}Z'_{21})$ is real.
Thus every chordless cycle has real alternating ratio, as
required.  After the forest rescaling every entry of the entire
matrix is real.

We have proved projective equivalence to a real representation.
If $DW$ is real for a complex diagonal matrix $D$, write
$D=HU$ with $H$ positive diagonal and $U$ diagonal unitary.
Then $UW=H^{-1}(DW)$ is real as well.  This gives phase
equivalence and completes the proof.
\end{proof}

For rank two, the realness condition is also the rank-three
Hessian condition in \cite[Proposition~5.10]{D2BHKL}.
The proof above keeps the original labels and gives the
corresponding test in every rank by explicit contractions.

\subsection{Conditional occupation laws recover the component tests}

Write $f_W(x)=\sum_Bp_B(W)x^B$.
For disjoint sets $C,D$ such that $C$ is independent and the
event $C\subseteq B$, $B\cap D=\varnothing$ has positive
probability, the normalized polynomial
\begin{equation}\label{d2:conditional-minor-law}
 \frac{\left.\partial_C f_W\right|_{x_j=0\ (j\in D)}}
      {\left.\partial_C f_W\right|_{x_j=0\ (j\in D),\,
                    x_i=1\ (i\notin C\cup D)}}
\end{equation}
is the squared absolute Pl\"ucker law of the represented minor
obtained by contracting $C$ and deleting $D$.
The variables in $C$ disappear after differentiation.
To see the assertion, choose a frame whose first $|C|$ basis
columns are those being contracted.  Expansion along them
identifies every remaining maximal minor with the corresponding
original minor, up to one common nonzero scalar.  Squared
absolute values and normalization remove that scalar.

Every represented canonical component can be obtained as such
a minor, with each virtual interface label replaced by an
original label on its opposite side.  At a single two-sum,
choose a circuit through the interface in the other component,
and retain one other element $f$ of that circuit.
Extend the circuit with $f$ removed to a basis containing the
interface element $e$, and contract that basis with $e$ removed.
The remaining representation has rank one, while $e,f$ remain nonzero
and parallel because their original circuit has contracted to
that pair.  Delete all other labels.  The other side is now a
parallel pair, so the two-sum relabels the interface by $f$.
This choice contracts the full rank that is removed; the
conditioning event therefore remains nonempty.
Repeating along the tree
recovers the desired represented component up to projective
equivalence.  All choices are determined by the matroid and
retain the component's projective class.

\begin{corollary}\label{d2:data-only-fibre-count}
From the complete occupation probabilities of any complex
subspace, form its labelled matroid and its canonical forest.
For each three-connected vertex choose a component minor as
above and form its conditional law
\eqref{d2:conditional-minor-law}.
The exponent $c(W)$ in the fibre count $2^{c(W)}$ is
the number of these vertices whose conditional law has at least
one strictly positive discriminant
\eqref{d2:plucker-triangle-discriminant}.
The result is independent of the component-minor choices.

For a unitary matrix, the same procedure applied to the graph
projection computes $c(U)$ from its single middle-particle
transition matrix.
\end{corollary}

\begin{proof}
The conditional laws recover the represented components up to
projective equivalence, and Theorem~\ref{d2:probability-realness}
tests whether each one is real.  This projective property is
unchanged by the allowed choices of minor and by positive
coordinate rescaling.  The unitary graph law is recovered from
the middle block by the previous sections, so it gives the
same tests. The graph frame transposes to $[I\mid U^T]$ up to
a common scalar. Exchange the two sets of labels and change basis
to obtain $[I\mid\overline U]$. This exchanges input and output
positions in the chart and preserves the represented realness tests.
\end{proof}

\section{Absolute-value fibres of stable marked rational curves}
\label{d2:stable-curve-fibres}

The rank-two rescaling theorem also determines the complete fibres
on the compactification by stable marked rational curves.  We use
the continuous map constructed by Baker, Huh, Kummer and Lorscheid
\cite[Theorem~6.48(2)]{D2BHKL}, under Kapranov's identification of
the Chow quotient of $\operatorname{Gr}(2,N)$ with
$\overline M_{0,N}$ \cite[Chapter~IV]{D2Kapranov}.  Write
\begin{equation}
 \Phi_N:\overline M_{0,N}(\mathbb C)
 \longrightarrow \mathrm{HC}(L(2,N)^\boxtimes),
 \qquad N\geq3.
 \label{d2:stable-curve-map}
\end{equation}
Here $\mathrm{HC}(L(2,N)^\boxtimes)$ is the Hausdorff
compactification of the positive-rescaling orbit space of
multiaffine quadratic Lorentzian polynomials with full squarefree
support.  The map sends a
Chow cycle to the coordinatewise absolute-square image of its
underlying set.  We classify the fibres over the image of
\eqref{d2:stable-curve-map}.

A stable labelled rational curve $X$ consists of its dual tree
$T$ and the configurations of special points on its irreducible
components.  At each internal vertex $v$, the special points
include both the original marked points and all incident nodes.
Every one of these labels is retained.  Let $c(X)$ be the number
of vertices whose complete labelled configuration is not
projectively equivalent to its complex conjugate.

\begin{theorem}\label{d2:stable-curve-complete-fibre}
For every $N\geq3$ and every stable labelled curve
$X\in\overline M_{0,N}(\mathbb C)$, the entire fibre of
$\Phi_N$ through $X$ consists precisely of the stable curves
obtained by independently conjugating its component
configurations.  In particular,
\begin{equation}
 \bigl|\Phi_N^{-1}(\Phi_N(X))\bigr|=2^{c(X)}.
 \label{d2:stable-curve-count}
\end{equation}
The sharp maximum in every size is
\begin{equation}
 \max_{X\in\overline M_{0,N}(\mathbb C)}
 \bigl|\Phi_N^{-1}(\Phi_N(X))\bigr|
 =2^{\lfloor(N-2)/2\rfloor}.
 \label{d2:stable-curve-sharp-bound}
\end{equation}
After identifying global complex conjugation, the fibre has one
point when $c(X)=0$, and $2^{c(X)-1}$ points otherwise.
\end{theorem}

\begin{proof}
At an internal vertex $v$, deleting $v$ partitions the original
marked labels into its incident branches.  The corresponding
Chow-cycle component is the torus-orbit closure of the rank-two
configuration obtained by replacing each special point on that
component by the parallel class of original labels in its branch.
Thus the maximal-cell matroid of this orbit closure records the
entire branch partition.  This is the Chow component description
used in \cite[Section~6.3.6]{D2BHKL}.

Coordinatewise absolute square preserves the support of every
Pl\"ucker vector.  The image of a Chow cycle therefore records
its maximal-cell matroids.  Their branch partitions recover every
labelled internal-edge split, and hence the dual tree.  The image
also records, separately on each maximal-cell support, the
positive-rescaling orbit of the absolute-square Pl\"ucker
coordinates.  By \cite[Lemma~6.50]{D2BHKL}, the intersection with
each fixed support stratum is one such orbit.  The rank-two fibre
theorem \cite[Lemma~5.17]{D2BHKL} says that the corresponding
complex rescaling class is determined up to complex conjugation.
Applied to the parallel extension at $v$, it determines the
complete labelled special-point configuration at $v$ up to
conjugation.

Consequently every curve in the fibre has the same labelled dual
tree, and each component configuration is either the original
one or its conjugate.  Conversely, every independent choice of
these conjugations gives a stable curve: identify the same
paired node labels on the chosen marked projective lines.  Nodal
gluing introduces no further parameter.  The absolute-square
image of each torus-orbit component remains unchanged, so the
image of the complete Chow cycle remains unchanged.  This is
the union-of-conjugates argument from the proof of
\cite[Lemma~6.60]{D2BHKL}, applied in every size.

A stable tree automorphism fixing every marked leaf fixes every
internal edge and vertex, since the labelled splits determine
them.  Moreover, all node labels remain part of the component
configurations.  Two independent choices therefore give the
same stable labelled curve precisely when they differ only at
projectively self-conjugate component configurations.  This proves
\eqref{d2:stable-curve-count}.

For the sharp bound, let $d_v$ be the valence of an internal
vertex, counting both marked leaves and node branches.  The tree
identity is
\begin{equation}
 \sum_{v\text{ internal}}(d_v-2)=N-2.
 \label{d2:stable-curve-valence-budget}
\end{equation}
Every three-point configuration on $\mathbb P^1$ is projectively
real.  Each vertex counted by $c(X)$ therefore has $d_v\geq4$
and contributes at least two to
\eqref{d2:stable-curve-valence-budget}.  Hence
$c(X)\leq\lfloor(N-2)/2\rfloor$.

For even $N$, choose a stable tree all of whose internal vertices
have valence four.  It has $(N-2)/2$ internal vertices.  On each
component choose a labelled four-point configuration with
non-real cross ratio.  For odd $N$, choose a tree with
$\lfloor(N-2)/2\rfloor$ valence-four vertices and one
valence-three vertex, with non-real four-point configurations
at every valence-four vertex.  These trees exist in every stated
size: one may arrange the internal vertices in a chain and attach
enough labelled leaves to give the prescribed valences.  The
case $N=3$ is the single trivalent vertex.  The resulting curves
attain the bound in \eqref{d2:stable-curve-sharp-bound}.

Finally, global conjugation flips all $c(X)$ nontrivial binary
choices simultaneously.  It fixes the unique choice when
$c(X)=0$, and otherwise pairs distinct choices.  This proves the
last assertion.
\end{proof}

\begin{remark}
Baker, Huh, Kummer and Lorscheid prove that the maps in sizes
$N=4,5$ have a single conjugation orbit in each fibre
\cite[Lemmas~6.59--6.60]{D2BHKL}.  Their Example~6.62 gives
four distinct points in a fibre for every $N\geq6$.
Theorem~\ref{d2:stable-curve-complete-fibre} gives the
count and attained maximum for every labelled stable curve in
every size, using their rank-two fibre theorem and complete
Chow component description.  Its target restriction to the image
of $\Phi_N$ is part of the statement; surjectivity onto the
whole Lorentzian Hausdorff compactification is not required.
\end{remark}

\section{A question in small characteristic}
In sizes greater than four, for a nontrivial involution in the excluded characteristics of
Theorem~\ref{linearboundary}, when does equality of the middle
norm-minors force equality of all blocks? The invisible linear
combinations in the proof need not be differences of two realizable
arrays. Corollary~\ref{char2orth} illustrates the distinction.

\appendix
\section{Complementary products over a field}\label{app:gale}
We prove Theorem~\ref{d2:configuration-input}. Fix the field $k$
and the two ordered bases in the chart
\begin{equation}\label{gf:common-chart}
 [I_n\mid A],\qquad A\in\mathrm{GL}_n(k).
\end{equation}
Any mate has these same two bases because their product is nonzero.
Write the stability inequalities as
\begin{equation}\label{gf:stability}
 2r(S)>|S|\qquad(\varnothing\ne S\subsetneq[2n]).
\end{equation}
Weak inequalities mean semistability and follow from the two bases.
\subsection{The associated principal-minor system}

The linear algebra in this subsection is valid over any field. For
$A\in\mathrm{GL}_n(k)$ define
\begin{equation}\label{gf:J-source}
 J(A)=\begin{pmatrix}0&A\\A^{-1}&0\end{pmatrix}.
\end{equation}
Its first and second blocks of indices are labelled by the two ordered
bases in \eqref{gf:common-chart}.

\begin{lemma}\label{gf:principal-minor-encoding}
Two points of the common chart \eqref{gf:common-chart} have the same
projective complementary-product coordinates if and only if their
matrices $J(A)$ have equal corresponding principal minors of all orders.
\end{lemma}

\begin{proof}
Normalize all complementary products by the nonzero product associated
with the two displayed bases. A principal submatrix of $J(A)$ selected
by left indices $I$ and right indices $J$ has determinant zero if
$|I|\ne|J|$. If $|I|=|J|=s$, its determinant is
\begin{equation}\label{gf:principal-minor-formula}
 (-1)^s\det A[I,J]\det A^{-1}[J,I].
\end{equation}
Jacobi's complementary-minor identity gives
\[
 \det A^{-1}[J,I]
 =(-1)^{\sum I+\sum J}
   \frac{\det A[I^c,J^c]}{\det A}.
\]
The product in \eqref{gf:principal-minor-formula} is therefore the
normalized complementary Pl\"ucker product for the basis whose identity
labels are $I^c$ and whose $A$-labels are $J$, with its fixed ordering
sign. Every complementary product occurs this way. Principal minors
with unequal block sizes add only identically zero coordinates. This
proves both implications.
\end{proof}

We use the following form of inverse-nullity.

\begin{lemma}\label{gf:inverse-nullity}
For an invertible $n\times n$ matrix $A$ and index sets $I,J$,
\[
 \operatorname{rank}A^{-1}[J,I^c]
 =\operatorname{rank}A[I,J^c]+|J|-|I|.
\]
\end{lemma}

\begin{proof}
The nullspace of the map $A[I,J^c]:k^{J^c}\to k^I$ consists of the
vectors $x\in k^{J^c}$ for which $Ax\in k^{I^c}$. The map $x\mapsto Ax$
identifies this nullspace with the nullspace of
$A^{-1}[J,I^c]:k^{I^c}\to k^J$. Equating their nullities and applying
rank--nullity proves the formula.
\end{proof}

\begin{lemma}\label{gf:irreducibility-stability}
For a semistable configuration in \eqref{gf:common-chart}, $J(A)$ is
irreducible if and only if the configuration is stable. Every fibre of
the complementary-product map containing a stable point consists entirely of stable points.
\end{lemma}

\begin{proof}
Suppose a proper nonempty set of the indices of $J(A)$, with left part
$I$ and right part $J$, has zero outgoing block. Then
\[
 A[I,J^c]=0,\qquad A^{-1}[J,I^c]=0.
\]
Lemma~\ref{gf:inverse-nullity} gives $|I|=|J|$. The subset of projective
labels consisting of the identity columns in $I^c$ and the $A$-columns
in $J^c$ has $2(n-|I|)$ elements and lies in the coordinate subspace of
dimension $n-|I|$. This is a proper nonempty tight subset, so the
configuration is not stable.

Conversely, let $S$ be a proper nonempty tight subset of a semistable
configuration. The two complementary bases each contain at most
$r_C(S)$ labels of $S$. Their intersections with $S$ partition a set
of $2r_C(S)$ labels, so each contains precisely $r_C(S)$. Write their
index sets as $I,J$. The identity columns in $I$ already span $S$;
therefore $A[I^c,J]=0$ and $|I|=|J|$. Inverse-nullity gives
$A^{-1}[J^c,I]=0$. Thus $J(A)$ is reducible.

Principal-minor-equivalent matrices have the same labelled
irreducible-block partition by \cite[Lemma~2.4]{D2CGGR}. Hence a
principal-minor mate of an irreducible $J(A)$ is irreducible. Apply
Lemma~\ref{gf:principal-minor-encoding} on a common complementary-basis
chart and use the equivalence just proved.
\end{proof}

\subsection{The structure of stable represented matroids}

For a rank-$n$ matroid on $2n$ elements satisfying
\eqref{gf:stability}, put
\[
 d(S)=2r(S)-|S|.
\]
A two-separation $S\mid S^c$ means that both sides contain at least two
elements and $r(S)+r(S^c)=n+1$. A separation is called \emph{good} if
it is nested with every other two-separation. Two separations are nested
when at least one of their four intersections is empty.

\begin{lemma}\label{gf:nested-separations}
Every two-separation of a matroid satisfying
\eqref{gf:stability} has
\begin{equation}\label{gf:balanced-separation}
 d(S)=d(S^c)=1.
\end{equation}
All its two-separations are pairwise nested.
\end{lemma}

\begin{proof}
Both deficiencies are positive integers, and their sum is two. This
proves \eqref{gf:balanced-separation}; in particular each side has odd
cardinality.

Suppose $S\mid S^c$ and $T\mid T^c$ cross. The four intersections are
nonempty. Rank submodularity and cardinality modularity give
\[
 2=d(S)+d(T)\ge d(S\cap T)+d(S\cup T)\ge2.
\]
Consequently $d(S\cap T)=1$, so $|S\cap T|$ is odd. Applying the same
argument to $S,T^c$ shows that $|S\cap T^c|$ is odd. Their disjoint
union is $S$, contradicting the odd cardinality of $S$.
\end{proof}

The canonical Cunningham--Edmonds decomposition of a connected matroid
is a tree of three-connected matroids, circuits and cocircuits, with
one virtual element at each end of every tree edge. Its edges are
precisely the good two-separations. It is unique with the standard
restriction excluding adjacent circuit vertices and adjacent cocircuit
vertices, and it is compatible with duality
\cite{D2CunninghamEdmonds,D2DensityCritical}. By
Lemma~\ref{gf:nested-separations}, in our setting every two-separation
is an edge of this canonical tree.

\begin{lemma}\label{gf:stable-two-sum}
The following statements hold for represented matroids over any field.
\begin{enumerate}
\item Splitting a configuration satisfying
\eqref{gf:stability} at a two-separation, and completing both sides
by their common interface line, gives two configurations that each
satisfy \eqref{gf:stability} and have twice as many labels as their rank.
\item A represented two-sum of two configurations with these properties
again has these properties.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion write the two parts as $S_1,S_2$ and their
spans as $V_1,V_2$. Their intersection is a line $\ell$, since
$r(S_1)+r(S_2)=n+1$. Add the label $e_i=[\ell]$ to each part. If
$r_i=r(S_i)$, Lemma~\ref{gf:nested-separations} gives
$|S_i|=2r_i-1$, so the completed part has $2r_i$ labels.

A subset not containing the added label inherits the strict inequality
from the original configuration. For a proper subset
$U\cup\{e_i\}\subsetneq S_i\cup\{e_i\}$ containing that label,
use the original proper subset $U\cup S_j$, where $j\ne i$.
The rank identity
\[
 r(U\cup S_j)=r_i(U\cup\{e_i\})+r_j-1
\]
gives
\[
 2r(U\cup S_j)-|U\cup S_j|
 =2r_i(U\cup\{e_i\})-|U\cup\{e_i\}|>0.
\]
This includes $U=\varnothing$; the added point has rank one.

For the converse, glue the two component vector spaces along their
specified nonzero lines and delete the two interface labels. The
result has rank $n=r_1+r_2-1$ and $2n$ labels. For a subset with parts
$U_i\subseteq E_i\setminus\{e_i\}$, set $\epsilon_i=1$ if the
interface line is in the span of $U_i$, and set $\epsilon_i=0$
otherwise. Then
\[
 r(U_1\cup U_2)=r_1(U_1)+r_2(U_2)-\epsilon_1\epsilon_2.
\]
Thus its deficiency is
\[
 d_1(U_1)+d_2(U_2)-2\epsilon_1\epsilon_2.
\]
If one $U_i$ is empty, the corresponding $\epsilon_i$ is zero and
the nonempty part has positive deficiency. If both are nonempty and
$\epsilon_1\epsilon_2=0$, positivity is again immediate. In the
remaining case each $d_i(U_i)\ge1$. If both were one, adding the
interface point would give deficiency zero. Component stability then
forces $U_i=E_i\setminus\{e_i\}$ for both $i$, so the original subset
is the whole ground set. For every proper nonempty subset, at least
one deficiency is therefore at least two, proving strict positivity.
\end{proof}

\begin{corollary}\label{gf:balanced-canonical-components}
Every canonical component of a stable rank-$n$ configuration on $2n$
labels is itself stable and has $2r_v$ elements, where $r_v$ is its
rank. For $n\ge2$, the components are three-connected and have at least
four elements. If there are $a$ components, then
\begin{equation}\label{gf:tree-rank-budget}
 \sum_v(r_v-1)=n-1.
\end{equation}
\end{corollary}

\begin{proof}
Apply the splitting part of Lemma~\ref{gf:stable-two-sum} along the
canonical tree. A circuit of size at least three has $r=|E|-1$, and a
cocircuit of size at least three has rank one; neither satisfies
$|E|=2r$. They therefore do not occur. Each tree edge reduces the
sum of component ranks by one, so
$n=\sum_v r_v-(a-1)$, which is \eqref{gf:tree-rank-budget}.
\end{proof}

\subsection{Cuts and component Gale duality}

A cut of an irreducible matrix is a proper subset of its indices with
at least two indices on each side, such that both off-diagonal blocks
have rank one. For a matrix in block form
\[
 M=\begin{pmatrix}H&\alpha\beta^T\\
                   \eta\zeta^T&K\end{pmatrix},
\]
cut-transposing the second block replaces it by
\begin{equation}\label{gf:cut-transpose-definition}
 \begin{pmatrix}H&\alpha\eta^T\\
                   \beta\zeta^T&K^T\end{pmatrix}.
\end{equation}
Changing the rank-one factorizations changes the result only by
diagonal similarity \cite[Remark~2.11]{D2CGGR}.

\begin{lemma}\label{gf:cuts-separations}
For a stable configuration $[I_n\mid A]$, the cuts of $J(A)$ are
precisely the two-separations of its represented matroid, with the same
labelled bipartitions.
\end{lemma}

\begin{proof}
Let a subset of the indices of $J(A)$ have left part $I$ and right
part $J$, and put $i=|I|$, $j=|J|$. Write
\[
 r_1=\operatorname{rank}A[I,J^c],\qquad
 r_2=\operatorname{rank}A[I^c,J].
\]
The two off-diagonal blocks of $J(A)$ across this partition each
consist of two independent rectangular blocks. By
Lemma~\ref{gf:inverse-nullity}, their ranks are
\begin{equation}\label{gf:cut-ranks}
 2r_1+j-i\quad\hbox{and}\quad2r_2+i-j.
\end{equation}
Both are one precisely when
\begin{equation}\label{gf:cut-equations}
 r_1+r_2=1,\qquad j-i=2r_2-1.
\end{equation}

Let $S$ be the configuration subset consisting of identity labels $I$
and $A$-labels $J$. Its rank is $i+r_2$, and the rank of its complement
is $n-i+r_1$. Equations~\eqref{gf:cut-equations} say precisely that
$S\mid S^c$ is a two-separation and that $|S|=2r(S)-1$.
The latter condition holds for every two-separation by
Lemma~\ref{gf:nested-separations}. The lower bounds on the side sizes
in the definitions agree. This proves both directions.
\end{proof}

\begin{lemma}\label{gf:cut-is-partial-gale}
Under the identification in Lemma~\ref{gf:cuts-separations},
cut-transposition is the Gale duality of one of the two represented
components. The other component remains unchanged. This statement,
including its displayed matrix formula below, holds over any field.
\end{lemma}

\begin{proof}
After ordering the two parts, choose the orientation for which the
matrix has the form
\begin{equation}\label{gf:two-sum-matrix}
 A=\begin{pmatrix}B&pq\\0&D\end{pmatrix},
 \qquad P=[B\ p],\qquad Q=\begin{bmatrix}q\\D\end{bmatrix}.
\end{equation}
Here $B$ has $r$ rows and $r-1$ columns, $p$ is a column,
$D$ has $s-1$ rows and $s$ columns, $q$ is a row, and $n=r+s-1$.
Equation~\eqref{gf:cut-equations} gives this form. Invertibility of
$A$ implies that $P\in\mathrm{GL}_r(k)$ and
$Q\in\mathrm{GL}_s(k)$: $B$ and $D$ have their maximal possible
ranks, $p$ is outside the column span of $B$, and $q$ is outside the
row span of $D$.

Write
\[
 P^{-1}=\begin{bmatrix}U\\w\end{bmatrix},\qquad
 Q^{-1}=[v\ V].
\]
The equations $UP=[I_{r-1}\ 0]$, $wP=[0\ 1]$,
$Qv=(1,0,\ldots,0)^T$ and $QV=(0,I_{s-1})^T$ give
\begin{equation}\label{gf:two-sum-inverse}
 A^{-1}=\begin{pmatrix}U&0\\vw&V\end{pmatrix}.
\end{equation}

Order the indices of $J(A)$ first by the top $r$ left indices and
the first $r-1$ right indices, then by the remaining left and right
indices. Its two diagonal blocks are
\[
 H=\begin{pmatrix}0&B\\U&0\end{pmatrix},\qquad
 K=\begin{pmatrix}0&D\\V&0\end{pmatrix}.
\]
Its cross factors are
\[
 \alpha=\binom p0,\quad
 \beta=\binom0{q^T},\quad
 \eta=\binom0v,\quad
 \zeta=\binom{w^T}0.
\]
Substituting these in \eqref{gf:cut-transpose-definition} and restoring
the original left/right order gives $J(A')$, where
\begin{equation}\label{gf:partial-gale-map}
 A'=\begin{pmatrix}B&pv^T\\0&V^T\end{pmatrix}
    =G(P,Q^{-T}).
\end{equation}
The completed first component is $[I_r\mid P]$; in the second
component $[I_s\mid Q]$, the first identity label is the interface.
Thus \eqref{gf:partial-gale-map} is precisely Gale duality of the second
component, with all original and interface labels retained.

If the opposite off-diagonal block in $A$ vanishes, interchange the
roles of the two sides and use the same calculation. Finally,
diagonal similarity of $J(A)$ gives independent row and column
rescalings of $A$, and $J(A)^T=J(A^{-T})$. These are precisely
projective equivalence and global Gale duality on the chart.
\end{proof}

\begin{lemma}\label{gf:component-reconstruction}
The projective equivalence class of a stable labelled configuration
determines the projective equivalence classes of all its represented
canonical components, including their virtual labels. Conversely,
these represented components and their labelled tree determine the
global projective equivalence class.
\end{lemma}

\begin{proof}
Each edge is an intrinsically determined bipartition of the original
label set. The intersection of the spans of its two sides is its
interface line, so that line is recovered from the configuration.
At each vertex, the original labels belonging to that vertex and
the interface lines of its incident edges give all the labels of
the represented component. Their span recovers its vector space.
This description also applies to a vertex whose labels are all
virtual. It agrees with recursive splitting by
Lemma~\ref{gf:stable-two-sum}.

Conversely, form the direct sum of the component vector spaces and
identify the two interface lines at each tree edge. Each component
space embeds into the result. Different nonzero scalar choices in
these identifications are absorbed by rescaling whole component
spaces, successively from the leaves of the tree. There is no cycle
compatibility condition because the graph is a tree. After deleting
the virtual labels, the resulting projective configuration is
therefore unique up to projective equivalence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d2:configuration-input}]
Use a common nonzero complementary product to choose the chart
\eqref{gf:common-chart}. Lemmas~\ref{gf:principal-minor-encoding}
and~\ref{gf:irreducibility-stability} identify the fibre with
principal-minor-equivalent irreducible matrices of the form $J(A)$,
modulo row and column rescaling of $A$.

Theorem~1.1 of \cite{D2CGGR} says that two irreducible matrices
over any field have equal principal minors if and only if a sequence
of cut-transpositions takes one to a matrix diagonally equivalent
to the other. It applies to $J(A)$ with all its zero entries.
By Lemmas~\ref{gf:cuts-separations}
and~\ref{gf:cut-is-partial-gale}, every step Gale-dualizes one side
of a two-separation and remains, up to diagonal similarity, in the
class of matrices $J(A')$.

Every two-separation is an edge of the canonical tree. Duality
commutes with two-sums and carries the canonical decomposition to
the same tree with its components dualized. Hence a cut operation
flips all components on one side of a tree edge. Each component is
stable after duality: the dual rank formula and
\eqref{gf:stability} give the same strict inequalities. Gluing
preserves stability by Lemma~\ref{gf:stable-two-sum}. The canonical
tree therefore remains the same throughout these operations.

The edge-side flips and the global flip generate all independent
vertex flips. To see this, root the tree. The flip at a vertex is
the product of the flip of its rooted subtree and the flips of the
rooted subtrees of all its children; for the root, use the global
flip as its subtree flip. These operations are involutions on
component projective classes. They generate precisely the choices
of taking or not taking the Gale dual of every component.

Lemma~\ref{gf:component-reconstruction} shows that two such choices
give the same labelled global orbit precisely when the choices agree
on every nonself-associated component. There are $2^c$ choices.
Every one preserves all complementary products, either by the
cut-transpose formula or by global Gale invariance. This proves
both completeness and the count.

The argument took place over $k$. Even if the cut sequence is first
chosen over an extension, rank-one factors exist over $k$ and the final
diagonal similarity descends by propagating entry ratios along the
strongly connected graph. For direct sums the two bases restrict to
bases in each summand. The irreducible-block partition is fixed by
\cite[Lemma~2.4]{D2CGGR}. Apply the stable classification within each
block and multiply the counts. Both compared configurations here are
split sums, so there are no off-block extension parameters.
\end{proof}
\subsection{All configurations with a nonzero complementary product}

The complementary products also have a direct description on the
whole chart, including configurations that contain tight sets without
splitting along them. The additional parameters occur between stable blocks.

\begin{theorem}\label{nonsplit}
Fix any nonzero system of complementary products in the image over $k$.
Choose a pair of complementary bases with nonzero product. The data
determine a partition of their labels into balanced blocks, each with
its own stable complementary-product fibre. Choose one representative
$A_i$ from each of these fibres by Theorem~\ref{d2:configuration-input}.
All projective classes over the original data are obtained as follows.
Use any directed acyclic graph on the labelled blocks, and on each
arrow $i\to j$ choose any nonzero rectangular matrix $X_{ij}$ of the
corresponding shape. Put the $A_i$ on the diagonal and the $X_{ij}$
in the indicated positions, with zero elsewhere. The only remaining
identifications are
\[
 X_{ij}\longmapsto t_iX_{ij}t_j^{-1},\qquad t_i\in k^\times .
\]
In particular, over a field of order $Q$ the number of classes equals
\[
 2^c\sum_{\Gamma}
 \frac{\prod_{i\to j\text{ in }\Gamma}(Q^{n_i n_j}-1)}
 {(Q-1)^{b-h(\Gamma)}}.
\]
Here $b$ is the number of blocks, $n_i$ their ranks, $c$ the total
number of components with two Gale choices, $\Gamma$ ranges over
acyclic directed graphs on these $b$ vertices, and $h(\Gamma)$ counts
weak components including isolated vertices.
\end{theorem}
\begin{proof}
The principal minors of $J(A)$ determine its labelled irreducible
blocks by \cite[Lemma~2.4]{D2CGGR}. Put these blocks in a topological
order for the directed graph of nonzero entries, with row index at
the tail. Since $J(A)^2=I$, each diagonal block squares to the identity.
Its two colour classes therefore have equal size, and its two
off-diagonal rectangles are square mutual inverses. Thus the induced
blocks of $A$ are upper triangular by blocks with stable diagonal
charts, by Lemma~\ref{gf:irreducibility-stability}.

Conversely any choices in the statement give an upper triangular
matrix by blocks in a topological order. Its inverse has that same
form. Every principal minor of $J(A)$ factors over its diagonal
blocks and is independent of all the $X_{ij}$. The labelled
partition is unchanged because an interblock directed cycle is
impossible. In the chosen chart projective equivalence consists of
row and column scalings. On the connected support of $A_i$ the
stabilizer has one common row scalar and its reciprocal on the
columns, proving the stated equivalence. This action preserves the
nonzero block graph. Its stabilizer on the off-diagonal data consists
of the scalars constant on each weak component. Dividing the number
of choices by the resulting orbit size gives the formula.
\end{proof}

\clearpage\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}